\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,microtype,xcolor,fancyhdr}
\usepackage[textwidth=5.92in,textheight=8.55in,centering,headheight=16pt,headsep=18pt,footskip=27pt]{geometry}
\definecolor{ink}{HTML}{162E46}
\definecolor{sea}{HTML}{00665F}
\definecolor{stone}{HTML}{466172}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfdisplaydoctitle,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={Finite attainment and prime spectra in index coding},pdfauthor={},pdfsubject={Zero-error index coding and undecidability},pdfkeywords={index coding, matrix equations, undecidability, zero error, finite fields}}
\pdftrailerid{}
\input{glyphtounicode}\pdfgentounicode=1
\setlist{itemsep=3pt,topsep=6pt,leftmargin=*}
\allowdisplaybreaks[2]
\renewcommand{\sectionmark}[1]{\markboth{Section \thesection}{}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3.3ex \@plus -1ex \@minus -.2ex}{2.1ex \@plus .2ex}{\normalfont\Large\bfseries\color{ink}\raggedright}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-3.1ex\@plus -1ex \@minus -.2ex}{1.35ex \@plus .2ex}{\normalfont\large\bfseries\color{sea}\raggedright}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\FF}{\mathbb F}
\newcommand{\NN}{\mathbb N}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cE}{\mathcal E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\MAIS}{MAIS}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\begin{document}
\thispagestyle{empty}
\begingroup
\setlength{\parindent}{0pt}
{\color{sea}\sffamily\bfseries\small INFORMATION THEORY \quad / \quad COMPUTABILITY}
\hfill{\small 16 December 2026}\par
\vspace{13pt}{\color{sea}\hrule height 1pt}\vspace{22pt}
{\color{ink}\fontsize{26}{31}\selectfont\bfseries
Finite attainment and prime\\spectra in index coding\par}
\vspace{20pt}
{\color{sea}\sffamily\bfseries Abstract}\par\medskip
We construct directed single-unicast index coding instances with
zero-error broadcast length either \(4t\) or \(4t+1\) at every message
width \(t\) and over every alphabet. With arbitrary encoders and decoders,
the primes at which some width attains \(4t\) can form any computably
enumerable set. We give the first attaining width in terms of a stopping
time and determine the effect of every composite alphabet. Consequently
a fixed instance of known broadcast rate four can have an undecidable
set of attaining primes.\par\medskip
The converse extracts an abelian group from a single fiber of an optimal
encoder. Tests on three of four coordinates force homomorphisms satisfying
prescribed matrix equations, even when the maps are singular.
A finite system of equations with rank-one errors at every width supplies
the extra symbol.\par\medskip
For vector-linear codes we obtain the same prime spectra at rate three.
Here each receiver has at most three interferers. A quantitative converse
also yields undecidability of the asymptotic linear comparison at three,
with a gap uniform over fields for each negative instance. We distinguish
this comparison from finite attainment and from the unrestricted
asymptotic problem.\par
\vspace{16pt}
{\small\textbf{Keywords.} Zero-error coding, finite fields, matrix equations,
undecidability, interference alignment.\par}
\endgroup
\clearpage
\tableofcontents\clearpage

\section{Introduction}\label{intro}

Suppose that a broadcast with four symbols per message symbol is
asymptotically optimal. How long a block will one need to meet that
rate exactly? A particularly simple version of this question arises
when a construction already comes within a single symbol of the
optimum at \emph{every} block length. The cost of failure then tends to
zero at a known rate. We show that the first success can still grow
faster than any computable upper bound.

A finite directed graph \(G\) specifies the side information. Each
vertex \(i\) wants its own word and knows precisely the words at its
out-neighbors. There is one transmitter, with all the words available.
Decoding is exact on every tuple of words. Write \(\ell_b(G,t)\) for the
least broadcast length in base \(b\) when each word has \(t\) symbols in
that base. A code may use any functions. A base is just an integer
\(b\ge 2\). We call \(t\) the width. The broadcast rate in base \(b\) is
\(\inf_{t\ge 1}\ell_b(G,t)/t\). Throughout, rate is measured as cost,
so a smaller rate is better.

For an instance at rate four define its \emph{prime spectrum} by
\[
 \cP_4(G)=\{p\text{ prime}:\exists t\ge 1,\ \ell_p(G,t)=4t\}.
\]
At fixed \(p,t\) finite search suffices. Thus \(\cP_4(G)\) is computably
enumerable, meaning that a program can list its elements, possibly with
repetitions. We establish the converse under the uniform one-symbol
bound. We write \(v_p(b)\) for the exponent of \(p\) in \(b\), and use
\(\infty\) for a threshold that is never met.

\begin{theorem}[Unrestricted prime spectra]\label{main}
From a program enumerating a set \(S\) of primes one can effectively
construct a finite directed single-unicast instance \(G\) with
\(\MAIS(G)=4\), where \(\MAIS\) is the maximum size of an induced
acyclic set, such that the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There are thresholds \(d_p\in\{1,2,\ldots\}\cup\{\infty\}\), finite
exactly for \(p\in S\), for which
\begin{equation}\label{master}
 \ell_b(G,t)=4t+
 \begin{cases}
  0 &\text{if }t v_p(b)\ge d_p\text{ for every }p\mid b,\\
  1 &\text{otherwise}.
 \end{cases}
\end{equation}
This holds for every \(b\ge2\) and \(t\ge1\).
\item At prime bases there is always a vector-linear optimal encoder.
At composite bases one may code independently on prime factors,
with a final packing of symbols.
\item Formula \eqref{dformula} below gives the finite thresholds exactly
in terms of the running time of a counter program derived from the
enumerator.
\end{enumerate}
In particular every base has broadcast rate four and \(\cP_4(G)=S\).
\end{theorem}

Corollary~\ref{samegraph} also gives the exact cost of imposing extension-field linearity on this same graph. A single graph can exhibit an arbitrarily long interval of widths on which extension-field linearity costs one extra symbol.\par
Here and below an optimal encoder attains the least \emph{integer}
length. We do not determine the exact number of possible broadcast
values when it lies strictly between two consecutive powers of the
base. In the equality case we do determine this number.

\begin{example}\label{exintro}
Use a program listing the primes congruent to one modulo four. In the
resulting graph, widths over base \(65=5\cdot13\) attain rate four from
some point on. At base \(35=5\cdot7\), every width costs one extra
symbol. In both cases the encoder can mix all components of all words.
The obstruction at \(7\) survives this freedom.
\end{example}

We can instead let \(S\) consist of the primes whose indices are halting
programs. This gives a \emph{single} graph for which the existence of
a successful width is undecidable as the base prime varies. A different
quantifier order gives another consequence.

\begin{theorem}[A common width]\label{common}
There is a computable family of graphs with \(\MAIS=4\) and
\(4t\le\ell_b(G,t)\le4t+1\) over every base. It is undecidable which of
the following alternatives holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A single positive width attains \(4t\) in every base. It admits
linear codes over every finite field at that same width.
\item The cost is \(4t+1\) for every base and every positive width.
\end{enumerate}
\end{theorem}

The constructions for Theorems \ref{main} and \ref{common} are different.
In the first one, even a program that halts at every prime incurs a
characteristic-dependent initialization cost. The second uses finite
quotients of finitely presented groups.

\subsection{Linear encoders}

For a finite field \(F\), let \(b_F(G,t)\) denote the least length in
field symbols with an \(F\)-linear encoder on width-\(t\) words.
Decoders may be arbitrary. Put
\[
 \beta_F(G)=\inf_{t\ge1}\frac{b_F(G,t)}t,\qquad
 \beta_{\mathrm{lin}}(G)=\inf_{F\text{ finite}}\beta_F(G).
\]
A vertex \(j\ne i\) is an interferer of \(i\) if \(i\) does not know
its message. The following bounds count missing side information.

\begin{theorem}[Linear prime spectra]\label{linmain}
For the same input program as in Theorem~\ref{main}, there is a graph
\(L\) with \(\MAIS(L)=3\), at most three interferers per receiver, and
each message interfering at most seven times, such that
\[
 b_{\FF_p}(L,t)=3t+\mathbf1_{\{t<d_p\}} .
\]
Over every finite field \(F\) the cost is \(3t\) or \(3t+1\), and
\(\beta_F(L)=3\). Formula \eqref{extensionwidth} gives the cutoff over
each extension field. The common-width alternatives of
Theorem~\ref{common} also hold in the linear setting at three on a
second such family, with all finite fields in place of all bases.
\end{theorem}

The next theorem is about a different task. Here even the value of
the limiting linear cost relative to a fixed integer is in question.

\begin{theorem}[Asymptotic comparison]\label{asym}
There is an effective family with the interference bounds of
Theorem~\ref{linmain}, \(\MAIS=3\), and \(3\le\beta_F\le4\) for every
finite field, on which no computably enumerable set of graphs contains
all cases with \(\beta_F=3\) for every \(F\) and excludes all cases with
\(\beta_{\mathrm{lin}}>3\). In the latter cases the positive gap may
depend on the graph.
\end{theorem}

The conclusion gives undecidability for comparison with three both
over a prescribed finite field and upon minimizing over finite fields.
At threshold two a finite alignment test suffices
\cite{MCJ}. We recall the argument in Section~\ref{alignment}.
We make no inference from a lower bound on linear cost to a lower
bound of the same size on the unrestricted cost.

\subsection{Proof architecture}

The common intermediate problem is to solve a finite list of
noncommutative polynomial equations in square matrices. Two graph
constructions let us use this problem at the same width as the code.

\begin{itemize}
\item For unrestricted codes we reserve four messages called outputs.
An optimal broadcast uses up its entire alphabet when these messages
vary. Its inverse at one broadcast value gives four functions of the
other messages. A counting argument yields an abelian group operation
at each of three sites. Singular maps are allowed because a fourth site
permits comparisons through an independent, invertible direction.
\item For linear codes we work directly in a space of dimension \(3t\).
A representation of a wire by a graph of a linear map implements matrix
arithmetic through intersections. We give an effective constant bounding
the loss when a code uses \(3t+d\) coordinates.
\end{itemize}

A separate algebraic construction stores a computation in the joint
eigenvalues of commuting matrices. The multiplicities decrease along a
trajectory. This permits an arbitrarily long forced run while keeping
a fixed fraction of the total space at the start. Multiplicative order
prevents the clock from wrapping before halt. Counting dimensions and
Frobenius conjugates gives the first successful width.

The extra symbol comes from an incompatible collection of matrix
identities with a rank-one approximation in every dimension. We use
this collection only in statements about finite attainment. It would
destroy the distinction needed for Theorem~\ref{asym}, where we use
a machine whose halt state has zero space instead.

\subsection{Relation to prior work}

Two companion manuscripts use related algebraic constructions.
\emph{Multilinear characteristic sets of matroids} also uses the
shift and centralizer obstruction and the encoding of a characteristic
by a counter computation. \emph{Universality and strict positivity in
linear rank cones} uses a related clock for branching computations.
We give all arguments for the coding constructions here. In particular,
extracting a group from an arbitrary encoder needs a separate
analysis of which edge labels are invertible.

Bar-Yossef, Birk, Jayram and Kol \cite{BYBJK} developed the minrank
and acyclic-set bounds for index coding. Alon, Hassidim, Lubetzky,
Stav and Weinstein \cite{AHLSW} studied block coding and confusion
graphs. For linear programming bounds on the broadcast rate see \cite{BKL}. Ong \cite{Ong} gives finite and asymptotic solutions for small
single-unicast instances, including examples in which the alphabet size
matters for finite attainment. The distinction between linear and
unrestricted codes can be large \cite{LS}. Our use of a linear solution
in the achievability direction therefore leaves a substantive converse
problem.

El Rouayheb, Sprintson and Georghiades \cite{ESG} connected perfect
index codes, network coding and matroid representations. Effros,
El Rouayheb and Langberg \cite{EEL} established an equivalence allowing
nonlinear codes. The passage to a fixed broadcast value in our proof
is in this tradition. Here the side-information pattern also forces
a coordinatization by a group and its endomorphisms. This allows us to
keep exactly four independent outputs while the number of constraints
increases.

Dougherty, Freiling and Zeger \cite{DFZ} related scalar-linear network
solvability to polynomial equations. Connelly and Zeger \cite{CZ,CZrates}
studied vector codes and noncommutative alphabets. Das and Rai
\cite{DR} investigated how changing message dimension affects the
characteristics admitting a vector solution. Our problem permits
matrix products in a specified order. Tracking the dimension over the
prime field is necessary even with fully nonlinear encoding over a
composite alphabet.

The projective arithmetic in the linear proof is related to the von
Staudt constructions of K\"uhne, Pendavingh and Yashfe \cite{KPY}.
K\"uhne and Yashfe \cite{KYearly} proved undecidability of multilinear representability, with applications to network coding. Their later work \cite{KY} used groups and approximate representations
to prove undecidability for entropic and almost multilinear
representability. The latter setting involves rank errors that vanish
after normalization. Yashfe \cite{Yas} studied the analogous recognition
problem for limits of entropy functions. In our linear comparison we
use rank errors in both directions, with a conversion constant depending
only on a finite circuit. The conversion has a different objective from
rank stability of equations \cite{BBG}, which asks for nearby exact
solutions.

Li \cite{Li} proved undecidability of network coding together with
results on conditional independence and information inequalities.
An anonymous manuscript \cite{Anon} treats asymptotic single-unicast
index coding and optimality tests. Its Section~5.4 gives
undecidability of finite zero-error attainment over some alphabet
when an integral limiting optimum is supplied. Our question fixes
the optimum at four, keeps every width within one symbol of its lower
bound and asks for simultaneous control of the entire alphabet
spectrum. This yields a single graph for which the prime is the
input to an undecidable problem. The use of approximate group
representations in \cite{Anon} also motivates comparison with the
linear problem. Our asymptotic reduction uses an explicit counter
simulation and has a linear negative conclusion. Neither argument
requires an entropy-cone recognition theorem.

At symmetric rate \(1/2\), Maleki, Cadambe and Jafar \cite{MCJ}
gave a criterion in terms of alignment constraints. Krishnan and
Lalitha \cite{KL} studied sufficient and necessary conditions at
symmetric rate \(1/3\). Our linear comparison at three allows
arbitrary block length, and its negative alternative excludes
sequences even over changing finite fields.
\section{Finite alphabets, equations and defects}\label{prelims}
\subsection{Counting broadcasts}

Let \(N_G(q)\) be the minimum number of possible broadcast values
when every message is one letter of an alphabet \(\cA\) of size \(q>1\).
The tuples of letters yielding a particular broadcast form its
\emph{fiber}. A decoder exists if and only if, within each fiber, any two
tuples agreeing on its side information agree on its demand. Necessity
follows by applying the decoder. For sufficiency, define the decoder
on each observed combination by the unique demand and extend it
arbitrarily elsewhere.

In the confusion graph \cite{AHLSW}, two tuples are adjacent when
some receiver has identical side information and different demands
on the two tuples. The fibers form color classes. Either formulation
gives a finite search for \(N_G(q)\). Also
\begin{equation}\label{length}
 \ell_b(G,t)=\ceil{\log_b N_G(b^t)}.
\end{equation}
A word of \(t\) symbols is just one letter in an alphabet of size
\(b^t\), and one may number the possible broadcasts.

\begin{lemma}[Acyclic bound]\label{mais}
An acyclic induced set of \(k\) vertices implies \(N_G(q)\ge q^k\).
\end{lemma}
\begin{proof}
Fix every letter outside this set. A sink can recover its own letter
given those fixed and the broadcast. Remove that sink with its letter
now known and repeat. Thus the broadcast determines all \(k\) letters.
This is the acyclic bound of \cite{BYBJK}.
\end{proof}

For fixed graph and alphabet, let \(c_t\) be either the linear or
unrestricted cost and put \(c_0=0\). Concatenation gives
\(c_{s+t}\le c_s+c_t\). Writing \(t=ak+r\) with \(0\le r<k\),
we have \(c_t\le ac_k+c_r\). Divide by \(t\) and take the upper
limit at each fixed \(k\) to obtain
\(\lim c_t/t=\inf_{k\ge1} c_k/k\). At \(k=\MAIS(G)\) the widths
with cost \(kt\), including zero, are closed under addition by
Lemma~\ref{mais}. There need be no successful positive width.

\subsection{Matrix models}

Use systems \(\cE\) of polynomial identities over \(\ZZ\) in
noncommuting variables, with arithmetic circuits allowing shared
expressions. A model in a unital ring interprets \(1\) as its identity.
Write
\[
 \cD_F(\cE)=\{t\ge1:\cE\text{ has a model in }M_t(F)\}.
\]
Direct sums give closure under addition. The defect at a matrix
assignment \(\mathbf X\) is
\[
 \delta_{\cE}(\mathbf X)
  =\max_{(f=g)\in\cE}\rk\big(f(\mathbf X)-g(\mathbf X)\big),
\]
zero for an empty system. Let \(\delta_F(\cE,t)\) be the minimum
defect at width \(t\), an integer in \([0,t]\).

A finite list of gates
\begin{equation}\label{gate}
 BA=C,\qquad A+B=C
\end{equation}
with variables and an identity wire suffices. Force a zero wire by
\(Z+Z=Z\), and negatives by requiring the sum to vanish. Compare
\(A=B\) by \(IA=B\). Use fresh internal wires even for an output that
must equal an earlier wire. Every exact assignment extends to the
gates and every gate model restricts to a solution. More generally
an assignment of defect \(d\) extends by exact evaluation, with rank
errors of at most \(d\) only at the final comparisons. No inverse is
used unless required by equations. Labels in a gate may repeat.

\subsection{The prime components of an alphabet}
\begin{lemma}[Primary reduction]\label{prime}
A model of \(\cE\) in \(\End(H)\) for some abelian group \(H\) of
order \(q\) exists if and only if
\[
 v_p(q)\in\cD_{\FF_p}(\cE)\qquad (p\mid q).
\]
\end{lemma}
\begin{proof}
Every endomorphism preserves each primary component \(H_p\) and its
subgroups \(p^jH_p\), inducing a linear map on
\[
 W_p=\bigoplus_{j\ge0}p^j H_p/p^{j+1}H_p.
\]
Each summand is an \(\FF_p\)-space. Their orders telescope to
\(|H_p|=p^{v_p(q)}\), so the dimension of \(W_p\) is \(v_p(q)\).
This passage preserves addition, negatives, composition and identity.
Conversely use the product of the additive groups of the spaces
\(\FF_p^{v_p(q)}\), acting componentwise by the models.
\end{proof}

For example an endomorphism of a cyclic group of order eight induces
the same binary scalar on three successive layers. Retaining them all
produces the required dimension three. Reducing only modulo two
would lose this information.
\section{Separating multiplication from addition}\label{four}
\begin{theorem}[Four-output realization]\label{fourreal}
From a system \(\cE\) one can construct a directed single-unicast graph
\(G_4(\cE)\) with four independent output messages such that
\(N_{G_4(\cE)}(q)\ge q^4\), with equality precisely when
\begin{equation}\label{fourcriterion}
 v_p(q)\in\cD_{\FF_p}(\cE)\quad\text{for every }p\mid q.
\end{equation}
Moreover for every finite field \(F\),
\begin{equation}\label{fourapprox}
 b_F(G_4(\cE),t)\le4t+\delta_F(\cE,t).
\end{equation}
\end{theorem}

There is a difficulty with singular matrices in a triangle of messages.
If an edge carries the pair \((x,-Ax)\), the second site may see
nothing at all. A counting argument that uses a freely variable
endpoint at each of two specified sites can then fail. We first put the
system in a form allowing all products to use invertible labels.
Unrestricted wires, including sums of invertible labels, will require
a weaker comparison at just one endpoint.

\subsection{Sums of units}
\begin{lemma}\label{twounits}
Unless \(t=1\) and \(F=\FF_2\), every matrix in \(M_t(F)\) is the
sum of two invertible matrices. It is also the sum of three.
\end{lemma}
\begin{proof}
Left and right multiplication by invertible matrices preserves the
property. Reduce the given matrix to a diagonal matrix of ones and
zeros by independent row and column operations. Over fields with more
than two elements every scalar is a sum of two nonzero scalars, so
diagonal decompositions suffice.

Over the binary field a zero scalar is \(1+1\). The two-dimensional
identity is \(U+(I+U)\) with
\[
 U=\begin{pmatrix}0&1\\1&1\end{pmatrix}.
\]
The rank-one diagonal \(\operatorname{diag}(1,0)\) has the same kind of
decomposition using \(U'=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
and \(\operatorname{diag}(1,0)+U'\).
For the identity of size three use \(V\) and \(I+V\), where \(V\)
is the companion matrix of \(x^3+x+1\), which has neither zero nor
one as a root. Now pair the ones. An unpaired one can be grouped with
a zero, or with a pair of ones if no zero is present. This covers
every case except the excluded scalar one. To obtain three summands
apply the two-summand statement to the matrix minus \(I\).
\end{proof}

\begin{remark}
The general two-unit result is often called Zelinsky's theorem
\cite{Zel}. We included the finite-dimensional proof to keep track of
the exact exception, which matters because our statements cover the
binary alphabet at width one.
\end{remark}

\subsection{A restricted gate list}

Call some wires \emph{units}, meaning that they must be invertible in
an exact solution. The identity is a unit. All products in the new
list will have three unit wires. Sums may involve any wires. We also
allow final equalities of arbitrary wires.

Start with the list \eqref{gate}. For each variable wire \(A\), including
computed quantities, choose a number \(k_A\in\{2,3\}\). Perform a
finite search over the scalar binary field for an exact assignment
of the original gates. If one exists, fix one and put \(k_A=2\)
for binary value zero and \(k_A=3\) for binary value one. If none
exists, use two throughout. This preprocessing is effective. We need
no polynomial time assertion about it.

Introduce unit wires \(A_i\), \(1\le i\le k_A\), and require
\begin{equation}\label{sumunit}
 A=\sum_{i=1}^{k_A} A_i
\end{equation}
by ordinary binary sums with fresh intermediate wires. The distinguished
identity \(I\) uses a singleton list consisting of \(I\). Keep every
original sum. Replace each gate \(BA=C\) by the unit products and
one comparison
\begin{equation}\label{expansion}
 D_{ij}=B_iA_j,\qquad \sum_{i,j}D_{ij}=C.
\end{equation}
Use fresh unit wires \(D_{ij}\) and evaluate the sum on fresh wires
before comparing. Intermediate sums are unrestricted. This uses a
bounded number of wires and gates per original gate.

\begin{lemma}\label{restricted}
In every unital ring an exact solution of the restricted list gives a
solution of \(\cE\). Over each finite field and at each positive width
there is a matrix assignment to the restricted list with all unit
labels invertible and maximum rank error at most \(\delta_F(\cE,t)\).
\end{lemma}
\begin{proof}
Distributivity in the displayed order proves the first assertion.
For the second take a minimizing assignment, extend it by evaluation
and decompose every wire by Lemma~\ref{twounits}. Compute the unit
products and sums exactly. Errors at original comparisons are retained
with precisely the same rank. In the scalar binary exception, if a
solution exists use the selected one, taking every unit summand equal
to one. Otherwise the minimum defect is one, so any assignment with
all units equal to one meets the required bound.
\end{proof}

The choice of two or three summands is fixed before the alphabet of
the code is known. In particular a single gate list will work for all
primary components in Lemma~\ref{prime}.

\section{The graph of tests}\label{tests}

\subsection{Message types and receiver rules}

Number four sites \(1,2,3,4\). Call the messages \(O_i\) outputs and
all others inputs. All are independent. Their names describe their
roles in a fiber where the outputs will be functions of the inputs.

Inputs are edges, three-site messages or tests.
An edge here is a message, hence a \emph{vertex} of the side-information
graph. Its orientation indicates two sites and a receiver rule.
It is unrelated to the direction of side-information arcs.

\begin{definition}[Receiver rules]\label{rules}
Give each receiver exactly the side information described below.
\begin{enumerate}
\item Output receiver \(i\) knows all tests and every incident edge
and three-site input. It knows no other outputs.
\item An ordinary edge \(i\to j\) has a receiver knowing all other
inputs and \(O_i\). A special parallel copy uses \(O_j\) instead.
\item A three-site input \(H\) is incident with \(1,2,3\). Its receiver
knows all other inputs and \(O_1\).
\item A test on input list \(D\) and site set \(J\) is a fresh message
\(T\). Its receiver knows the outputs \(O_j\) for \(j\in J\) and
all inputs except itself and the members of \(D\). Only edges and
three-site messages may be in \(D\).
\end{enumerate}
\end{definition}

Every test knows every other test. In the intended additive code over
an abelian group an edge \(i\to j\) labeled \(A\) contributes
\((x,-Ax)\) at \(i,j\). This description imposes no constraints on
arbitrary encoders. A triangle test lists the three edges of a triangle
and observes its three sites. To \emph{double} an edge means to add
one parallel copy with its special receiver and test the original and
the copy together on the endpoints.

\subsection{Frame and closing triangles}

Create one main identity edge \(e_{ij}\) on each of the six pairs of
sites, oriented in increasing order. Double each and test all four
triangles of main identity edges.

For each unit wire \(A\) other than the identity, create a main edge
\(e_{ij}(A)\) on each of \(12,23,13\) oriented in increasing order.
Double each of these. Put \(e_{ij}(I)=e_{ij}\). For every unrestricted
wire create just the two main edges \(e_{12}(A),e_{13}(A)\), with
no doubling. Include two new unrestricted wires \(Z_{12},Z_{13}\)
used only for their indicated edges, intended to be zero. No second
edge for either special wire is needed.

For each main nonidentity edge \(i\to j\) of label \(A\), and each
\(k\notin\{i,j\}\), do the following.
\begin{itemize}
\item Close the pair with the identity edge on \(jk\) by a fresh
edge \(i\to k\) labeled \(A\), and test the triangle.
\item If \(A\) is a unit, also close the pair with the identity
edge on \(ik\) by a fresh edge \(k\to j\) labeled \(A\), and test
that triangle.
\end{itemize}
Double all fresh closing edges for unit labels. Their originals
use the ordinary receiver rule even for decreasing orientations.
No further closure is performed on auxiliary edges or copies.

\subsection{Unit triangles}

For three unit labels \((A,B,C)\) take the edges
\[
 e_{12}(A),\quad e_{23}(B),\quad e_{13}(C).
\]
Test triangles \((A,I,A)\) and \((I,A,A)\) for every unit wire
\(A\ne I\). Test \((A,B,C)\) for each unit product \(BA=C\).
The three edges are distinct even for repeated labels.

\subsection{A test for pointwise addition}

For any three labels available respectively on \(12,13,13\), write
\(\mathsf{Sum}(A,B,C)\) for the following construction. Create a
three-site input \(H\) with intended contributions \((x,-Ax,-Bx)\).
Add these three tests.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Listed inputs & Sites & Purpose\\
\midrule
\(H,e_{12}(A)\) & \(1,2\) & Second contribution\\
\(H,e_{13}(B)\) & \(1,3\) & Third contribution\\
\(H,e_{13}(C),e_{23}\) & \(1,2,3\) & Sum identity\\
\bottomrule
\end{tabular}
\end{center}
Each use has a fresh \(H\) and fresh tests. Include the following
uses, with subscripts indicating the special zero wires.
\begin{enumerate}
\item Use \(\mathsf{Sum}(Z_{12},I,I)\) and
\(\mathsf{Sum}(I,Z_{13},I)\).
\item For each ordinary unrestricted wire \(A\), use
\(\mathsf{Sum}(A,Z_{13},A)\). This compares its two copies.
\item Use \(\mathsf{Sum}(A,B,C)\) for each required sum \(A+B=C\),
and \(\mathsf{Sum}(A,Z_{13},B)\) for each equality \(A=B\).
\end{enumerate}
The first zero wire could be omitted. We retain both to display the
two positions symmetrically. The number of vertices is at most a
constant times one plus the restricted gate list size. The explicit
side-information lists can require quadratic space.

\begin{example}[A zero map]
The edge \(1\to2\) for \(Z_{12}\) contributes \((x,0)\) in the
intended code. In the triangle at site two with the identity edge
on \(24\), its closing edge \(1\to4\) still permutes the first
output. A triangle at site one with the identity edge on \(14\)
would have a closing edge \(4\to2\) carrying zero to site two.
The latter triangle is deliberately absent.
\end{example}
\section{An abelian group from one fiber}\label{fiber}

Suppose that \(G_4(\cE)\) admits a code with \(q^4\) broadcast values.
Fixing every input, the four outputs must give \(q^4\) distinct
broadcasts since none of their receivers knows another output. This
also proves the lower bound in Theorem~\ref{fourreal}. Equality makes
this map bijective for every input tuple. Fix one broadcast value for
the rest of the converse. Its fiber contains exactly one tuple of
outputs for every tuple of inputs. Denote the four output functions
by \(f_1,f_2,f_3,f_4\).

The output receiver at site \(i\) implies that \(f_i\) depends only on
the tests and its incident inputs. Varying one ordinary edge \(i\to j\)
alone, with all other inputs fixed, permutes the output at \(i\).
Indeed the edge receiver has only \(O_i\) available in addition to
these fixed inputs, so two distinct edge values must yield different
\(O_i\)'s. The same conclusion holds for a copy at the head and for
a three-site input at site one. These statements hold in every context,
meaning every fixing of the remaining inputs.

\subsection{Tight counting}

\begin{lemma}\label{saturation}
Fix a test on \(D,J\) and every input outside \(D\) and the test.
For each test value \(\tau\), let \(S_\tau\subseteq\cA^J\) be the
output tuples on \(J\) obtained by varying the listed inputs in \(D\).
The sets \(S_\tau\) are pairwise disjoint. If each has at least
\(q^{|J|-1}\) elements, they all have exactly that many.
\end{lemma}
\begin{proof}
A common tuple for two distinct test values would make the side
information of the test receiver identical at the same broadcast.
Disjointness follows. Compare the sum of the cardinalities with
\(q^{|J|}\).
\end{proof}

Apply the lemma to a doubled edge and its copy. Each endpoint
projection is onto for every \(\tau\), one by varying the original
edge and one by varying its copy. Each \(S_\tau\) therefore has
exactly \(q\) pairs and is the graph of a bijection. Varying the
original edge alone permutes \emph{both} outputs. We have obtained
two freely variable endpoints on every doubled edge without issuing
two demands for any input.

\subsection{Transport of equalities}

Take two main edges \(X,Y\) meeting at site \(i\), with different
neighbors \(j,k\), where \(X\) is the identity edge on \(ij\).
Suppose that \(Y\) is either doubled or directed into \(i\).
Let \(Z\) be the closing edge on \(jk\) in the tested triangle.
When \(Y\) is an identity edge use the remaining main identity edge
as \(Z\). In all cases \(Z\) permutes the output at \(k\), because it
is doubled or has tail \(k\). Let \(W\) be a main edge between \(i\)
and the fourth site.

\begin{lemma}[Transport]\label{transport}
Fix all inputs except \(X,Y,W\). At a fixed value of \(W\), two choices
of \((X,Y)\) give the same value of \(f_i\) if and only if they do so
at every other value of \(W\).
\end{lemma}
\begin{proof}
Temporarily release \(Z\) and the test. Hold \(W\) fixed.
For each test value and each \(a\in\cA\), the identity edge \(X\)
allows us to set \(f_i=a\). Varying \(Z\) alone keeps this value and
produces \(q\) different pairs of outputs on \(j,k\) because it
permutes the output at \(k\). Thus there are at least \(q^2\)
triples. By Lemma~\ref{saturation} there are exactly \(q^2\) for
every test value. Fix the original test value again.

For each \(a\), exactly \(q\) pairs of outputs on \(j,k\) accompany
\(f_i=a\). We claim that these classes of pairs are disjoint.
Indeed, fixing \(Y\), first use \(Z\) to prescribe \(f_k\), then use
\(X\) to prescribe \(f_j\). The last change does not affect \(f_k\).
All \(q^2\) pairs therefore occur. Since there are exactly \(q^2\)
triples, each pair determines \(f_i\).

For fixed \(X,Y\) the pairs produced by varying \(Z\) exhaust the
class for the current \(f_i\). Two choices of \(X,Y\) give equal
\(f_i\)'s exactly when their sets of pairs agree. These sets are
independent of \(W\) because \(W\) is incident with neither \(j\)
nor \(k\). The equivalence follows, and restoring \(Z\) to its
original value does not affect \(f_i\).
\end{proof}

\begin{remark}[Why the endpoint matters]\label{warning}
Counting exactly \(q\) pairs per value of \(f_i\) would alone be
insufficient. Two classes might overlap, or even coincide. For
example, in an additive triangle with output contributions
\((x+z,-x+y,0)\), there are \(q^2\) triples, but the last two
coordinates cannot determine the first. The obstruction occurs when
the two edges entering the last site both have zero head maps.
The construction ensures surjectivity onto the specific pair used
in Lemma~\ref{transport}. We never apply transport with an undoubled
edge leaving the common site as \(Y\).
\end{remark}

\subsection{The group law from three independent directions}

Fix base values for all inputs, including every test, for the remainder
of the converse. At site \(i\), mark the base output as \(0_i\).
For any incident input its \emph{unary value} here is the output of
\(f_i\) obtained by varying only this input from base. For each of
the three incident main identity edges use the unary value as its
coordinate. These coordinates are bijective at this site. Their
definitions at the two ends of an edge need not yet agree.

Vary only these three edges, and let \(f(x,y,z)\) be the resulting
output in the site alphabet, suppressing subscripts. Thus
\[
 f(x,0,0)=f(0,x,0)=f(0,0,x)=x.
\]
By Lemma~\ref{transport}, equality on a pair of slots when the
remaining slot is zero persists at every common value of the remaining
slot. In particular we can move a single nonzero entry between two
slots, leaving the third slot fixed. This gives
\begin{align*}
 f(x,y,0)&=f(x,0,y)=f(0,x,y)\\
         &=f(y,x,0).
\end{align*}
In the last equality move \(y\) to the first slot. Define
\(x+y=f(x,y,0)\). The displayed identities give commutativity and
the formula for every pair of slots. We also have
\(f(x,y,0)=f(x+y,0,0)\). Transporting this equality and the
corresponding one for the last pair gives
\[
 f(x,y,z)=(x+y)+z=x+(y+z).
\]
The neutral element is zero. The first two slots are separately
bijective, so \(x+y=0\) is solvable for every \(x\). We have proved
that each site alphabet is an abelian group \(H_i\) of order \(q\).

\subsection{Exactly which pairs add}

Call a main edge admissible at a site if it is doubled or is directed
into that site. In particular every identity edge is admissible at
both sites. At the tail of an undoubled edge we will use its unary
value only.

\begin{lemma}\label{pairs}
Two admissible main edges to different neighbors at site \(i\)
give the sum in \(H_i\) of their unary values when every other input
is at base.
\end{lemma}
\begin{proof}
First suppose one edge is an identity edge with unary value \(w\).
For the other edge with unary value \(a\), use the identity edge to
the remaining neighbor as a spare slot. With the first identity edge
at base, one can replace the edge with unary value \(a\) by its base
input and put \(a\) in the spare slot. The output is unchanged by
definition. Use Lemma~\ref{transport} on that edge and the spare to
keep this equality as the first identity edge takes value \(w\).
The two identity edges add, giving \(a+w\).

Now take any two admissible edges with unary values \(a,b\). Replace
the first by its base value and put \(a\) on the spare identity edge.
Again apply transport, this time with the second edge varying. The
preceding case evaluates the new pair to \(a+b\).
\end{proof}

The proof gives no rule for two parallel inputs or an arbitrary
three-site input interacting with another edge. It does not require
a common group structure in different broadcast fibers.
\section{Recovering the equations}\label{recover}

For an oriented main edge \(i\to j\), coordinate its alphabet by the
unary output \(x\in H_i\) at the tail. This is possible for every
main edge, including an undoubled one. Define the map
\(A:H_i\to H_j\) by taking the negative of the unary output at
the head. Its pair of unary values is therefore
\[
 (x,-A(x)),\qquad A(0)=0 .
\]
We use the same letters for recovered maps and intended labels
only within calculations where the actual edge is clear. At this
point even two maps carrying identical labels can differ. For a
doubled edge \(A\) is a bijection. Reading it backwards replaces
it by \(u\mapsto -A^{-1}(-u)\). No additivity has been used.

\subsection{The triangle identity}

\begin{lemma}\label{triangle}
In a tested triangle of doubled main edges, order the three sites
arbitrarily and direct the edges forward in this order for the
calculation. Write \(A,B,C\) for the recovered maps on the first
step, second step and direct edge. Then \(C=BA\) and \(C\) is additive.
\end{lemma}
\begin{proof}
Hold all inputs outside the triangle and its test fixed. For each
test value there are at least \(q^2\) triples of observed outputs,
since with the first step fixed the direct edge can set the first
output and the second step can then set the second output without
altering the first. Here a direct edge and a second step may interact
at the last site only. Lemma~\ref{saturation} implies that each
first and second output pair determines the last output.

Set the test and all inputs outside the triangle at base. In the
coordinates of the three edges let their values be \(x,y,z\).
By Lemma~\ref{pairs} the outputs are
\[
 x+z,\qquad -A(x)+y,\qquad -B(y)-C(z).
\]
Compare \((x,A(x),z)\) and \((0,0,x+z)\) as choices of edge
coordinates, using zeros in the relevant groups. The first two
outputs agree, so
\begin{equation}\label{cauchy}
 C(x+z)=B(A(x))+C(z).
\end{equation}
Putting \(z=0\) gives \(C=BA\). Substitution gives additivity.
\end{proof}

Apply the lemma to the identity triangle on \(1,2,3\). Choosing each
of its edges in turn as the direct edge with its original orientation
shows that each map is an isomorphism. Taking the order \(1,2,3\)
shows that the isomorphisms compose consistently. Identify \(H_2\)
and \(H_3\) with \(H=H_1\) by the inverse isomorphisms on \(12\)
and \(13\). All three identity edges now have identity maps. No
identification involving the fourth alphabet is required.

For a unit variable \(A\) let its maps be \(A_{12},A_{23},A_{13}\).
The two consistency tests give
\[
 A_{13}=I A_{12}=A_{23} I.
\]
The direct map \(A_{13}\) is additive. Thus each unit variable gives
a single automorphism of \(H\), and the remaining unit triangles
give the required product equations.

\subsection{Pointwise sums without invertibility}

For an undoubled edge the map defined by its unary values is at first
only a function. We check all sums as equalities of such functions.

\begin{lemma}\label{sumcheck}
Each use of \(\mathsf{Sum}(A,B,C)\) forces
\(A_{12}(x)+B_{13}(x)=C_{13}(x)\) for every \(x\in H\).
\end{lemma}
\begin{proof}
For the first two-site test the first output ranges freely for each
test value by varying the three-site input alone. Lemma~\ref{saturation}
gives exactly \(q\) pairs for each test value, so the first output
determines the second. Set the test at base. Vary the three-site
input alone, using the resulting first output \(x\) as its coordinate.
Compare with varying the edge \(e_{12}(A)\) alone to first output
\(x\). The second output must be \(-A_{12}(x)\). Apply the other
two-site test to get the third output in the same way. The resulting
unary triple is
\[
 \big(x,-A_{12}(x),-B_{13}(x)\big).
\]

For the three-site test, fixing the three-site input at base and
varying the two listed edges gives all first and second output pairs
at every test value. Indeed \(e_{13}(C)\) sets the first and cannot
change the second, while \(e_{23}\) sets the second and cannot change
the first. The same counting lemma now gives uniqueness of the third
output at fixed first and second outputs.

Compare the unary triple just obtained with the three-site input at
base, edge \(e_{13}(C)\) at \(x\), and \(e_{23}\) at
\(-A_{12}(x)\), all tests at base. The two edges meet at site three,
where both are admissible. By Lemma~\ref{pairs} the third output is
\(-C_{13}(x)+A_{12}(x)\). It must equal \(-B_{13}(x)\).
\end{proof}

The two special sums give the zero functions. The consistency sums
identify the maps on \(12\) and \(13\) for each ordinary unrestricted
wire. The remaining sums and comparisons hold pointwise. All wires
representing the original variables and gate values are sums of unit
maps by \eqref{sumunit}, so these functions are endomorphisms. Any
intermediate wire for a partial sum also agrees pointwise with a sum
of endomorphisms. This yields an exact model in \(\End(H)\), and
Lemma~\ref{prime} gives \eqref{fourcriterion}.

This last use of the unit decomposition is important. Pointwise
addition alone does not force an arbitrary function on a group to be
additive. The definition of each original wire as a sum of additive
functions supplies exactly that implication.

\section{Constructing the broadcasts}\label{encode}

We first give a code over a vector space \(V=F^t\) for a restricted
gate assignment with all unit labels invertible and every residual of
rank at most \(d\). Extend it by the intended zeros for the two
special wires. Use the space
\[
 V^4\oplus F^d
\]
as broadcast alphabet. Begin the broadcast with the four output
messages in their blocks and zero in the last \(d\) coordinates.
Add the contributions of all edges, three-site inputs and tests.
An edge \(i\to j\) of label \(A\) adds \(x,-Ax\) at \(i,j\).
Copies have identical coefficients for their own input. Each three-site
message in \(\mathsf{Sum}(A,B,C)\) adds \((x,-Ax,-Bx)\) on
\(1,2,3\). Only tests can affect the last \(d\) coordinates.

Output receivers subtract the known contributions on their own
blocks. Every ordinary edge receiver can subtract the output message
and all other contributions at the tail. A copy receiver does the
same at the head and uses invertibility of its label. The three-site
receiver uses the first block. All these receivers know all tests.

\subsection{One choice per test}

Fix a test observing \(s\) sites. It can subtract the output messages
there and every contribution from a known input. On its \(s\) blocks
and the \(d\) extra coordinates, the interference from its listed
inputs has some linear image \(W\) supported on the \(s\) blocks.
If
\begin{equation}\label{spacebound}
 \dim W\le(s-1)t+d,
\end{equation}
there is a \(t\)-dimensional subspace disjoint from \(W\) in
\(V^s\oplus F^d\). Choose a linear isomorphism from the test's
message space to such a subspace and use it as that test's contribution.
Projection along \(W\) then permits decoding. Each test knows all
other tests, so these choices can be made independently. In particular
the same \(d\) coordinates are available to every test.

For a doubled edge the listed interference lies in the graph of
\(-A\), of dimension \(t\). Each of the first two tests of a sum
also sees a graph of this form, with the relevant label. For a unit
triangle write \(x,y,z\) for its edge inputs as in Lemma~\ref{triangle}.
With \(u=x+z\) and \(v=-Ax+y\), its third contribution is
\begin{equation}\label{third}
 -By-Cz=-Bv-Cu+(C-BA)x .
\end{equation}
Thus the dimension of the image is at most \(2t+d\). Identity
triangles are included here. For the closing triangles the equation
is exact. If the common site is the head of the labeled edge, order
the sites with the labeled edge followed by the identity edge and
the auxiliary edge direct. If it is the tail, order the sites with
the identity edge followed by the labeled edge and the auxiliary
edge direct. Reverse an identity edge when necessary by negating
its input coordinate. Both orderings give \eqref{third} with zero
residual.

For the last sum test write \(x\) for the three-site input and
\(z,y\) for the inputs on \(13,23\). The observed contributions
in the first two blocks are \(u=x+z\), \(v=-Ax+y\).
The third equals
\begin{equation}\label{thirdsum}
 -Bx-Cz-y=-Cu-v+(C-A-B)x.
\end{equation}
This proves \eqref{spacebound} in the remaining case. The same
calculation with \(B=0\) covers a final equality. Taking \(d\)
from Lemma~\ref{restricted} proves \eqref{fourapprox}.

\subsection{Combining prime components}

If \eqref{fourcriterion} holds, for each \(p\mid q\) we have an exact
model of the original system at width \(v_p(q)\). By the restricted
list construction and the code just proved we get a prime-field
broadcast with \(p^{4v_p(q)}\) values. Identify the alphabet of size
\(q\) with the product of these vector spaces by any bijection and
use the broadcasts in parallel. The number of values is
\(\prod_{p\mid q}p^{4v_p(q)}=q^4\). This completes the proof of
Theorem~\ref{fourreal}.

\begin{corollary}[Packing the extra symbols]\label{packing}
Suppose \(\delta_{\FF_p}(\cE,t)\le1\) at every prime and width.
Then \(G=G_4(\cE)\) has \(\MAIS(G)=4\) and satisfies
\[
 \ell_b(G,t)=
 \begin{cases}
  4t& t v_p(b)\in\cD_{\FF_p}(\cE)\text{ for all }p\mid b,\\
  4t+1&\text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
Take \(q=b^t\). At each prime use the code of width \(t v_p(b)\).
Together the extra symbols require at most
\(\prod_{p\mid b}p\le b\) values, so one base-\(b\) symbol suffices.
Theorem~\ref{fourreal} and \eqref{length} distinguish the two outcomes.
For a prime base a linear code attains the integer length in either
case. The four independent outputs form an acyclic set. At \(t=2\)
the length bound \(4t+1<5t\) excludes an acyclic set of size five by
Lemma~\ref{mais}.
\end{proof}
\section{Removing exact models while keeping one spare symbol}
\label{shift}

At this point every system gives a graph with an exact dimension test
but the spare cost in \eqref{fourapprox} can be as large as \(t\).
We show how to achieve defect at most one while retaining the exact
dimension set over each field.

\subsection{A shift and its square}

Let \(\mathcal S\) consist of the equations
\begin{equation}\label{bad}
 SS'=S'S=I,\quad SX=X^2S,\quad AX^2=X^2A,\quad (AX-XA)B=I.
\end{equation}
All equations are over \(\ZZ\). The order of factors on the far
right will matter in constructing \(B\).

\begin{lemma}\label{shiftlemma}
Over every field and at every positive width the minimum defect of
\(\mathcal S\) is one.
\end{lemma}
\begin{proof}
If \(S\) conjugates \(X\) to \(X^2\), conjugating the centralizer
of \(X\) gives the centralizer of \(X^2\). But
\[
 \{Y:YX=XY\}\subseteq\{Y:YX^2=X^2Y\}.
\]
Equality of dimensions makes these two subspaces equal. Hence the
third relation in \eqref{bad} implies \(AX=XA\), contradicting the
last relation.

Use the shift \(Xe_i=e_{i+1}\) for \(1\le i<t\) and \(Xe_t=0\).
Let \(A\) be the projection onto the odd-numbered basis vectors.
Then \(A\) commutes with \(X^2\) and
\[
 (AX-XA)e_i=(-1)^i e_{i+1}\quad (i<t),\qquad
 (AX-XA)e_t=0 .
\]
Thus \(B e_1=0\) and \(B e_{i+1}=(-1)^i e_i\) give
\((AX-XA)B=I-E_{11}\), where \(E_{11}\) is the first coordinate
projection. This works in characteristic two as well.

In the order listing odd positions first and then even positions,
each in increasing order, \(X^2\) is two consecutive shift chains.
Join the last odd position to the first even one, if the latter
exists. The resulting \(Y\) differs from \(X^2\) by rank at most
one and is a single shift chain. Let \(S\) send the original ordered
basis to this reordered basis and take \(S'=S^{-1}\).
Then \(SX-X^2S=(Y-X^2)S\). This proves the upper bound, including
\(t=1\), where the shift vanishes and only the last equation fails.
\end{proof}

\begin{example}
At \(t=5\), \(X^2\) has the chains
\(1\to3\to5\) and \(2\to4\). The added arrow is \(5\to2\).
The residual of the conjugacy equation has image spanned by \(e_2\).
The commutator equation has residual image spanned by \(e_1\).
These two error spaces are different. The code uses one spare
symbol because the receivers can accommodate the errors independently.
\end{example}

\subsection{A choice of corners}

For an idempotent \(D\), specifying equations \emph{in the corner}
\(D\) means introducing variables \(T=DTD\) and using \(D\) as
the identity in all of those equations. In a matrix algebra the
corner is naturally the full endomorphism ring of \(\im D\), with
maps extended by zero on \(\ker D\). This convention allows the zero
corner, which satisfies all such equations.

Given any \(\cE\), define \(\cE^+\) by introducing an idempotent \(D\),
placing \(\cE\) in the \(D\) corner and an independent copy of
\(\mathcal S\) in the \(I-D\) corner.
\begin{proposition}\label{spare}
For every field \(F\),
\[
 \cD_F(\cE^+)=\cD_F(\cE),\qquad
 \delta_F(\cE^+,t)=\mathbf1_{\{t\notin\cD_F(\cE)\}}\quad(t\ge1).
\]
\end{proposition}
\begin{proof}
In an exact model the second corner must have dimension zero by
Lemma~\ref{shiftlemma}. Then \(D=I\) and the original equations hold.
The converse extension uses this same idempotent. For the upper
bound at an arbitrary width take \(D=0\), all first-corner variables
zero, and the approximate assignment of Lemma~\ref{shiftlemma}
in the second corner. All support constraints hold exactly.
\end{proof}

In particular a reduction to exact matrix solvability can use this
operation without analyzing any approximate models of the original
system. The linear construction later in the paper shares this
property. For the asymptotic comparison we will deliberately avoid
the operation.

\section{A finite system simulating a program}\label{program}

We now construct systems for which the positive dimensions form either
the empty set or a final interval, independently in each prime
characteristic. The input to the construction is a program enumerating
\(S\). The same list of matrix equations must work over every finite
field.

\subsection{Counter convention}

Choose a deterministic counter machine \(M\) which, started with
\(p\) in its first counter and zeros elsewhere, halts exactly when
\(p\in S\). Its instructions can use increments and conditional
branches that test for zero and decrement on the nonzero branch.
Finite unconditional changes of state are allowed. The machine
simulates the enumerator, comparing each emitted integer with its
input. When it finds a match it halts. All other termination of the
enumerator is replaced by an infinite loop.

For clarity, the simulation needs only a finite number of natural
counters, with no bound imposed on their contents. A stack over
digits \(1,\ldots,B-1\) is represented by a base-\(B\) integer,
with the top digit least significant. The empty stack is zero.
Push multiplies by \(B\) and adds a digit. Transfer to a scratch
counter, incrementing it \(B\) times per unit removed. Transfer back
and add the digit. For pop remove units while recording a remainder
modulo \(B\) in finite control and incrementing a scratch counter
on each wrap. Transfer the quotient back. This gives the digit and
the remaining stack. Two stacks and a current symbol simulate a
tape, with blank returned on the empty stack. A unary input tape
can be written by decrementing the input counter. These instructions
give an effective program translation. See \cite{Dud} for precise
issues about restricted counter instruction sets. We use no bound of
two on the number of counters.

Each machine step changes any one counter by at most one. Introduce
a new start state which has no incoming transitions, a counting
state, and a distinguished halt with no outgoing transition. There
are no other terminal states. We first describe a scalar transition
rule over a finite field of characteristic \(p\) or its algebraic
closure.

\subsection{Clock and characteristic detection}

Use coordinates \(u,c,a,z_1,\ldots,z_l\) with \(u,c,z_i\) nonzero.
The parameter \(u\) is preserved. On the start state require
\[
 c=1,\qquad a=0,\qquad z_i=1\quad(1\le i\le l).
\]
On \emph{every} other state require \(c\ne1\), including halt.
In each transition replace \(c\) by \(cu\).

On the start transition and each counting transition make the
updates
\[
 a\longmapsto a+1,\qquad z_1\longmapsto z_1u.
\]
Use the two guards \(a+1=0\) and \(a+1\ne0\) on the old coordinates.
In the first case enter \(M\)'s initial state and in the second case
go to the counting state. This takes precisely \(p\) transitions in
characteristic \(p\), provided the clock has not yet returned to one.
The additive register then stays fixed.

For the remaining instructions let \(z_i=u^{h_i}\) represent a
counter of value \(h_i\). Multiply by \(u\) for increment and by
\(u^{-1}\) for decrement. Use \(z_i=1\) and \(z_i\ne1\) as the
zero and nonzero guards. Copy every coordinate not explicitly
updated. Let
\[
 T=T(p)=p+\text{the number of steps of \(M\) on \(p\)}
\]
with \(T=\infty\) in case of nontermination. This definition uses
the ordinary natural-number run, independently of any field
assignment. The initial configuration is at step zero and the
configuration entered by the last transition is at step \(T\).

\begin{lemma}\label{clock}
Suppose \(u\) has multiplicative order \(h\).
Up to step \(j<h\) along the prescribed run, the scalar simulation
is faithful and \(c=u^j\). If the run reaches step \(h\), it violates
the nonreturn guard.
\end{lemma}
\begin{proof}
Count the initial increments of \(z_1\) as increments of the first
counter, starting all counters at zero. After \(j\) steps every
counter is between zero and \(j\). Therefore at step \(j<h\),
\(u^{h_i}=1\) is equivalent to \(h_i=0\). The updates and
characteristic test are exact, proving the assertion by induction.
At step \(h\) the state is not the start, whereas \(c=1\).
\end{proof}

\subsection{Encoding the transitions}

The list of equations on the following active space has its own
identity, temporarily denoted \(I\). Each state has one branch if
unconditional and two for a conditional, with halt regarded as
a single branch with no transition. Write \(P_b\) for a branch
projection, \(Q_s\) for a state projection and \(P\) for the start
projection. We impose the following finite equations.

\paragraph{Coordinates.}
Use commuting matrices \(U,C,A,Z_1,\ldots,Z_l\) and two-sided
inverse matrices for \(U,C,Z_i\), commuting with all coordinates.
Use branch idempotents with
\[
 P_bP_{b'}=0\quad(b\ne b'),\qquad \sum_b P_b=I,\qquad
 Q_s=\sum_{b\text{ at }s}P_b .
\]
All branch projections commute with all coordinate matrices.
Impose \(CP=P\), \(AP=0\) and \(Z_iP=P\).

\paragraph{Guards.}
Each zero guard is a polynomial equation \(gP_b=0\). For a nonzero
guard require a two-sided inverse of \(P_bgP_b\) in the corner
\(P_b\). Thus use a fresh \(V=P_bVP_b\) and require
\[
 VgP_b=P_b,\qquad P_bgV=P_b .
\]
Include \(C-I\) as a nonzero guard on all nonstart branches.
This rule also handles the tests of the updated additive register
by taking \(g=A+I\).

\paragraph{Steps.}
For each nonhalting branch \(b\) going to state \(s\), take two
maps \(L_{b1},L_{b2}\) and two reverse maps \(R_{b1},R_{b2}\) with
\begin{align}
 L_{bi}&=Q_sL_{bi}P_b,\qquad R_{bi}=P_bR_{bi}Q_s,\nonumber\\
 R_{b1}L_{b1}+R_{b2}L_{b2}&=P_b,\label{joint}\\
 W L_{bi}&=L_{bi} f_{b,W}\qquad(i=1,2).\label{intertwine}
\end{align}
Here \(W\) runs over the coordinate matrices, and \(f_{b,W}\)
is the polynomial specifying the updated value at the source.
For inverse coordinates use the corresponding inverse monomial.
In particular \(UL_{bi}=L_{bi}U\) and \(CL_{bi}=L_{bi}CU\).
Only the coordinates and branch projections have the commutation
requirements above. The step maps need not commute with each other.

Equation \eqref{joint} says that the column of two maps is injective
on the branch. Conversely a jointly injective pair admits such reverse
maps by extending an inverse on its image. The target in these
conditions is a state, since the branch to use there is chosen by
the new guards.

\paragraph{Start fraction.}
With unrestricted fresh matrices impose
\begin{equation}\label{fraction}
 \sum_{\nu=1}^3 U_\nu P V_\nu=I .
\end{equation}
We record the elementary dimension criterion that will be used here
and for padding.
\begin{lemma}\label{ranktest}
For a square matrix \(D\) of size \(a\), the equation
\(\sum_{\nu=1}^k U_\nu D V_\nu=I_a\) is solvable precisely when
\(k\rk D\ge a\).
\end{lemma}
\begin{proof}
Use subadditivity for necessity. For sufficiency change bases
independently on the left and right to make \(D\) a coordinate
projection of rank \(r\). Partition the coordinates into at most
\(k\) parts of size at most \(r\). Each part's projection can be
obtained by mapping its basis vectors to distinct active coordinates
and back and killing the others. Absorb the initial base changes
into the two maps.
\end{proof}

\paragraph{Padding.}
Place all the preceding equations in the corner of a new idempotent
\(E\) in an ambient matrix algebra. Require every active variable to
be supported on \(E\), using \(E\) for the active identity. With
fresh ambient matrices impose
\begin{equation}\label{pad}
 U'_1EV'_1+U'_2EV'_2=I_{\mathrm{amb}} .
\end{equation}
Write \(\cE_M\) for the resulting system. By Lemma~\ref{ranktest}
the active dimension is at least half the ambient dimension and at
most three times the start dimension. In particular a positive
ambient dimension forces a nonzero start space. No characteristic,
running time or bound on matrix dimension has entered this finite
list of equations.
\section{The exact first width}\label{cutoff}

For a finite field \(F\) of order \(Q=p^f\) and finite \(T=T(p)\)
define
\begin{align}
 r_Q(T)&=\min\{e\ge1: Q^e-1>T\},\label{rq}\\
 s_T(m)&=\sum_{j=0}^T\ceil{m/2^j},\qquad
 m_T=\min\{m\ge1:s_T(m)\le3m\}.\label{st}
\end{align}
The last minimum exists. Indeed \(s_T(m)\le2m+T\) by bounding
the ceilings for \(j\ge1\) by \(m/2^j+1\). The strict inequality
in \eqref{rq} counts the final step into the halt state.

\begin{theorem}\label{dimensions}
If \(T(p)=\infty\), then \(\cD_F(\cE_M)\) is empty. Otherwise it is
the set of all integers at least
\[
 d(F)=r_Q(T)s_T(m_T).
\]
In particular, for \(F=\FF_p\) the cutoff in Theorem~\ref{main} is
\begin{equation}\label{dformula}
 d_p=r_p(T)s_T(m_T)
\end{equation}
when finite.
\end{theorem}

\subsection{Generalized eigenvalues and guards}

Work first on the active space of an exact positive model over \(F\).
Extend scalars to an algebraic closure \(K\). The coordinate matrices
commute. Split the space into generalized eigenspaces of the first
coordinate, then split each summand for the next coordinate and
continue. Commutation makes every previous summand invariant. We
obtain a direct sum of joint generalized eigenspaces. Refine them
by state, using the state projections. Write \(V_{s,\lambda}\) for
the summand in state \(s\) with scalar coordinate tuple \(\lambda\).

Each branch projection preserves these spaces. On \(V_{s,\lambda}\)
every coordinate \(W\) equals \(\lambda_W I+N_W\) with commuting
nilpotents \(N_W\). For any polynomial \(g\) in the coordinates,
\[
 g(W_1,\ldots,W_k)-g(\lambda)I
\]
is nilpotent there. In fact if \(N_i^{a_i}=0\), every monomial of
total degree greater than \(\sum_i(a_i-1)\) in the nilpotents
vanishes. Thus \(g\) is invertible for \(g(\lambda)\ne0\), and
nilpotent otherwise.

On the image of a branch projection in \(V_{s,\lambda}\), a nilpotent
guard cannot be invertible unless that image is zero. Likewise an
invertible guard cannot vanish there. This argument uses only
invariance under the guard, since invertibility on the full branch
implies injectivity on any subspace. It needs no simultaneous
commutation hypothesis on the auxiliary inverses. As the branches
are exhaustive and mutually exclusive on scalar tuples satisfying
the state requirements, every nonzero \(V_{s,\lambda}\) lies in its
unique allowed branch. If a state requirement fails, the space is
zero.

\begin{lemma}[Multiplicity propagation]\label{propagate}
Suppose \(V_{s,\lambda}\) has dimension \(m>0\) and its selected branch
\(b\) leads to \(s'\). Then
\[
 \dim V_{s',f_b(\lambda)}\ \ge\ \ceil{m/2}.
\]
\end{lemma}
\begin{proof}
For each coordinate \(W\), put \(\alpha=f_{b,W}(\lambda)\). Iterating
\eqref{intertwine} gives
\[
 (W-\alpha I)^a L_{bi}=L_{bi}(f_{b,W}-\alpha I)^a.
\]
For \(a\) sufficiently large the right side vanishes on the source
summand. Together with the support equations this places the image
of each step map inside \(V_{s',f_b(\lambda)}\). Joint injectivity
gives the inequality.
\end{proof}

\subsection{Counting compulsory trajectories}

Take any nonzero start summand. The start conditions leave only
\(u\), the eigenvalue of \(U\), free. This is a nonzero algebraic
element over a finite field and hence has finite multiplicative
order \(h\). By Lemmas~\ref{clock} and~\ref{propagate} every step
before halt propagates a nonzero summand with the actual scalar
configuration, up to the first possible clock return. If the run
has at least \(h\) transitions, this creates a nonzero summand with
clock one outside the start, contrary to the guard. Consequently
\(T<\infty\) and \(h>T\). In particular nontrivial Jordan blocks do
not permit a simulation with a short clock.

Let \(m_u\) be the dimension of the start summand of parameter \(u\),
for each parameter that occurs. At time \(j\le T\) that trajectory
requires at least \(\ceil{m_u/2^j}\) dimensions by repeated application
of Lemma~\ref{propagate}. Indeed rounding up then halving and rounding
up again gives the same answer as halving twice and rounding up.
For fixed \(u\) the clock eigenvalues \(1,u,\ldots,u^T\) are distinct,
and for different \(u\)'s the preserved coordinate distinguishes the
trajectories. Therefore for active dimension \(a\),
\begin{equation}\label{count}
 \sum_u s_T(m_u)\le a\le3\sum_u m_u .
\end{equation}

At least one \(u\) satisfies \(s_T(m_u)\le3m_u\), so
\(m_u\ge m_T\). The matrices are defined over \(F\). Coordinatewise
\(Q\)-th powering in a basis over \(F\) maps the start summand for
\(u\) semilinearly and bijectively to that for \(u^Q\). Every member
of this orbit has the same multiplicity. If its length is \(e\),
then \(u^{Q^e-1}=1\), hence \(Q^e-1\ge h>T\). There are at least
\(r_Q(T)\) members. Since \(s_T\) is nondecreasing, the left side of
\eqref{count} is at least \(r_Q(T)s_T(m_T)\). This gives the lower
bound on the ambient width. We used the minimality of \(m_T\) only
for a single qualifying orbit. No assumption that every start summand
individually satisfies the start fraction is needed.

\subsection{A model meeting the lower bound}

Take the extension of \(F\) of degree \(r=r_Q(T)\), and a generator
\(u\) of its cyclic multiplicative group. Its order is \(Q^r-1>T\).
Form a direct sum of blocks of dimensions \(a_j=\ceil{m_T/2^j}\) for \(0\le j\le T\).

On the \(j\)-th block define all coordinates by scalars from the
actual configuration at time \(j\). Project onto the blocks selected
by each branch. Use the appropriate scalar inverses for nonzero
guards. Lemma~\ref{clock} makes every such choice valid. At every
\(j<T\) choose a linear injection
\[
 K_0^{a_j}\ \longrightarrow\ K_0^{a_{j+1}}\oplus K_0^{a_{j+1}},
 \qquad K_0=\FF_{Q^r},
\]
possible since \(a_j\le2a_{j+1}\). Put its components into the two
step maps for that branch. At distinct source times in the same
branch, the target times are also distinct. The sum of these injections
is therefore injective on the entire branch. Extend a left inverse
on its image by zero on a chosen complement to obtain the reverse
maps. Scalar updates give \eqref{intertwine} block by block. Finally
\eqref{fraction} follows from \(s_T(m_T)\le3m_T\).

Restrict scalars to \(F\). Every coordinate, step, projection and
auxiliary map is \(F\)-linear, and restriction preserves the equations.
The active dimension is now \(d(F)\). Take \(k\ge1\) copies of this
active solution and extend by zero on an arbitrary complement.
By \eqref{pad} and Lemma~\ref{ranktest} this gives models at every
ambient width
\[
 kd(F)\le t\le2kd(F).
\]
Successive intervals meet since \(k+1\le2k\). This proves
Theorem~\ref{dimensions}.

\subsection{Scale and examples}

For \(T\ge1\), the minimum \(m_T\) is at most \(T\). Each of the
\(T+1\) summands in \(s_T\) is positive, so
\[
 (T+1)r_Q(T)\ \le\ d(F)\ \le\ 3T r_Q(T).
\]
For a halting computation the extension-degree factor is explicit.
In particular
\begin{equation}\label{extensionwidth}
 d(\FF_{p^f})=
 \ceil{r_p(T)/f}\,s_T(m_T)
\end{equation}
since \((p^f)^e-1>T\) is equivalent to \(fe\ge r_p(T)\).
For nonhalting inputs we set \(d(F)=\infty\) in every extension.

Take a program that immediately halts upon entry after counting
the characteristic. Then \(T(p)=p\). At \(p=2\) the list for
\(m=1\) is \(1,1,1\), so \(m_T=1\) and \(r_2(2)=2\), giving
\(d_2=6\). At \(p=3\) the value \(m=1\) fails and \(m=2\)
gives the list \(2,1,1,1\). Thus \(d_3=10\). At \(p=5\) the
list for \(m=2\) sums to seven, while \(m=3\) gives
\(3,2,1,1,1,1\). Hence \(d_5=18\).

\begin{proof}[Proof of Theorem~\ref{main}]
Use \(G_4(\cE_M^+)\). Proposition~\ref{spare} preserves the exact
dimension sets of Theorem~\ref{dimensions} and provides the defect
bound for Corollary~\ref{packing}. The latter gives exactly
\eqref{master}, the acyclic bound with equality and the claimed
encoders. The spectrum is \(S\) by the choice of the machine.
\end{proof}

For any admitted base \(b\), the first attaining width is
\begin{equation}\label{basewidth}
 \max_{p\mid b}\ceil{d_p/v_p(b)}.
\end{equation}
With the preceding immediate-halt program this gives the following
examples. At all smaller positive widths the cost is \(4t+1\).
\begin{center}
\begin{tabular}{@{}rlll@{}}
\toprule
Base & \(v_2,v_3,v_5\) & Required inequalities & First width\\
\midrule
\(4\) & \(2,0,0\) & \(2t\ge6\) & \(3\)\\
\(6\) & \(1,1,0\) & \(t\ge6,\ t\ge10\) & \(10\)\\
\(18\)& \(1,2,0\) & \(t\ge6,\ 2t\ge10\) & \(6\)\\
\(30\)& \(1,1,1\) & \(t\ge6,\ t\ge10,\ t\ge18\) & \(18\)\\
\bottomrule
\end{tabular}
\end{center}
Formula \eqref{basewidth} concerns unrestricted encoders.
Formula \eqref{extensionwidth} concerns linear matrix models.
The difference is significant even for prime-power bases, where
extension-field linearity may impose divisibility constraints beyond
prime-field linearity.
\section{Computability of finite attainment}\label{computability}

\subsection{Quantifier order}

For a fixed graph, dovetail finite searches over primes and positive
widths. Each successful equality \(\ell_p(G,t)=4t\) can be recognized
by testing all finite encoding tables and applying the fiber
criterion. Conversely Theorem~\ref{main} realizes every computably
enumerable set, even within the one-symbol promise. Thus the elementary
enumeration bound is exact.

We state the complexity conclusions for graph predicates with the
promise understood as a restriction on the images of the reductions.
Membership upper bounds refer to the natural formulas on finite
graphs without requiring a test of the promise. A predicate is
\(\Sigma^0_1\) if it is of the form \(\exists i\,R(x,i)\) with
computable \(R\), and \(\Pi^0_2\) if it is of the form
\(\forall i\,\exists j\,R(x,i,j)\). Completeness here uses computable
many-one reductions.

\begin{theorem}\label{complexity}
On graphs satisfying the one-symbol promise at four over every base,
the following lower bounds hold, with matching upper bounds for the
displayed predicates.
\begin{enumerate}
\item At any prescribed base \(b\ge2\), existence of a successful
width is \(\Sigma^0_1\)-complete.
\item Existence of a successful width at some base is
\(\Sigma^0_1\)-complete.
\item Success at some width for every prime, with width allowed to
depend on the prime, is \(\Pi^0_2\)-complete. The same holds with all
integer bases in place of primes.
\end{enumerate}
\end{theorem}
\begin{proof}
Finite search at fixed base and width gives the upper bounds, using
a computable enumeration of primes for the third predicate.

For the first two assertions, on input \(x\) for a
\(\Sigma^0_1\) predicate run the search for a witness \(i\).
List all primes if the search succeeds and no primes otherwise.
The graph of Theorem~\ref{main} succeeds in every base in the first
case and none in the second. The graph is built from the code of
the search, without running it to completion.

For the last assertion enumerate the \(i\)-th prime exactly when
a witness \(j\) to \(R(x,i,j)\) is found. Run the individual searches
in parallel by increasing a bound on \(i,j\). The prime spectrum is
all primes precisely for inputs satisfying the given
\(\Pi^0_2\) predicate. For these graphs all primes are admitted if
and only if all bases are admitted, by \eqref{master}.
\end{proof}

\begin{corollary}\label{bound}
For a suitable fixed graph there is no total computable function of
the prime bounding the first attaining width on the admitted primes.
For each fixed base there is also no total computable function of the
number of vertices bounding the first attaining width among successful
graphs of the stated family.
\end{corollary}
\begin{proof}
For the first take a computably enumerable undecidable prime set.
Bounded search up to the proposed function would decide membership.
For the second apply the same bounded search to the graphs in the
first reduction of Theorem~\ref{complexity}, using an undecidable
\(\Sigma^0_1\) predicate.
\end{proof}

The costs still obey
\[
 0\le\frac{\ell_b(G,t)}t-4\le\frac1t .
\]
Thus the asymptotic approximation problem on this family has an
explicit uniform modulus. The equality question at an unspecified
width remains undecidable.

\subsection{One width for every field and alphabet}

A different construction permits a common width in the positive case.
We use Bridson and Wilton's theorem \cite{BW} that there is no algorithm
deciding from a finite presentation whether a group has a nontrivial
finite quotient.

Let \(\Gamma=\langle g_1,\ldots,g_n\mid w_1,\ldots,w_s\rangle\).
Use matrix variables \(G_i\) with two-sided inverses and impose the
relators. Add
\begin{equation}\label{group}
 \sum_{i=1}^n\sum_{j=1}^2
 U_{ij}(G_i-I)V_{ij}=I .
\end{equation}
All \(U,V\) here are unrestricted. Call the resulting system
\(\cE_\Gamma\).

\begin{lemma}\label{quotient}
The following conditions are equivalent.
\begin{enumerate}
\item The group \(\Gamma\) has a nontrivial finite quotient.
\item The system \(\cE_\Gamma\) has a positive-dimensional model
over some finite field.
\item For some \(t_0\ge1\) the system has a model of dimension
\(t_0\) over every finite field.
\end{enumerate}
\end{lemma}
\begin{proof}
Given a model over a finite field, the group maps to a finite general
linear group. If the image were trivial then every term on the left
of \eqref{group} would vanish. This proves \(2\Rightarrow1\).

Given a nontrivial finite quotient \(K\), use its regular permutation
action on \(t_0=|K|\) basis vectors. Some generator acts by a nonidentity
translation. Its cycles have equal length at least two. A vector fixed
by that permutation is constant on each cycle, so
\(\dim\ker(G_i-I)\le t_0/2\) in every characteristic, even one dividing
\(|K|\). Apply Lemma~\ref{ranktest} with two terms for this generator
and put all other terms zero. This proves \(1\Rightarrow3\).
The remaining implication is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{common}]
Apply Corollary~\ref{packing} to \(\cE_\Gamma^+\). If the group
has a nontrivial finite quotient, take \(t=t_0\) from
Lemma~\ref{quotient}. For every \(p\mid b\), the dimension
\(t_0 v_p(b)\) is obtained by a direct sum of \(v_p(b)\) copies.
Thus this same width works for every base. At every finite field
the assignment at \(t_0\) also gives a linear code directly by
\eqref{fourapprox}. If there is no nontrivial finite quotient, no
positive dimension works at any prime, so the upper cost is always
required. A distinction between the cases would contradict
\cite{BW}.
\end{proof}

The common-width conclusion uses the implication from a finite
quotient to a regular representation. Arbitrary success at different
widths over each prime would not suffice. For example the immediate-halt
program in Section~\ref{cutoff} succeeds at all primes, with
\(d_p\ge p+1\), so no single width works there.

\section{Three blocks for linear encoders}\label{linear}

The second graph construction eliminates the fourth output by taking
advantage of linearity. It also controls approximate satisfaction of
the equations in the reverse direction. In this section \(\cE\) is
given as arithmetic circuits with inputs, constants zero and one,
binary sums and ordered products, and a list of equalities between
computed wires. We first allow no subtraction. Section~\ref{negative}
below explains how to handle signs while preserving rank estimates.

\begin{theorem}[Linear realization]\label{linearreal}
One can construct a graph \(G_3(\cE)\) and a computable constant
\(C_{\cE}\ge1\) such that for every finite field and width,
\begin{equation}\label{sandwich}
  \frac{\delta_F(\cE,t)}{C_{\cE}}\le
  b_F(G_3(\cE),t)-3t\le\delta_F(\cE,t).
\end{equation}
The graph has \(\MAIS=3\), at most three interferers at each receiver,
and each message interferes at most seven times. The numbers of
vertices and missing side-information arcs are linear in the size of
the circuits and comparisons plus one.
\end{theorem}

\subsection{Subspaces and decoding}

If the broadcast has length \(L\), write its matrix as blocks
\(B_i:F^t\to F^L\) and put \(P_i=\im B_i\). Write \(D_i\) for
the set of interferers of receiver \(i\). Decoding with arbitrary
functions is possible exactly when
\begin{equation}\label{interference}
 \dim P_i=t,\qquad P_i\cap\sum_{j\in D_i}P_j=0
 \quad\text{for all }i .
\end{equation}
Indeed, a kernel vector with a nonzero demanded component and zero
known components yields indistinguishable inputs. This excludes
both a nontrivial kernel of \(B_i\) and a nonzero intersection.
Conversely the receiver subtracts known terms and projects along
the interference sum. Every assignment of spaces satisfying
\eqref{interference} can be realized by choosing bases. In particular
the choice of the decoder class has no effect once the encoder is
linear.

A \emph{point} in the construction is a logical variable for a
\(t\)-dimensional subspace. We first describe tests on such points,
then explain how to give each message just one receiver. At length
\(3t\) the two test conditions are
\begin{align*}
 \text{direct triple }(P,Q,R)&:\quad \dim(P+Q+R)=3t,\\
 \text{line test }(P,Q,R)&:\quad \dim(P+Q+R)\le2t .
\end{align*}
In particular, when \(P,Q\) are direct, the line test imposes
\(R\subset P+Q\). The name is projective. The vector space \(P+Q\)
has dimension \(2t\).

\subsection{Occurrence messages and their identification}

For each direct triple create four separate occurrence messages
\(P_1,P_2,Q,R\). Give \(Q\) interference set \(\{P_1\}\), and
give \(R\) interference set \(\{P_2,Q\}\). Here \(P_1,P_2\) are
two uses of the same logical point. For each ordinary line test
use three fresh occurrence messages as the interference set of
one fresh receiver, whose desired message occurs nowhere else.
With \(L=3t+d\), it can be assigned a space disjoint from their
sum precisely when that sum has dimension at most \(2t+d\).
All unspecified demands have empty interference.

For each point order its occurrences in an arbitrary chain.
For consecutive occurrences \(P,P'\), introduce fresh \(U,V\)
with interference sets
\[
 D_U=\{P\},\qquad D_V=\{P,U\}.
\]
Add two fresh line receivers with interference sets
\(\{P,U,P'\}\) and \(\{P,V,P'\}\), using the actual occurrence
messages. No further copies are introduced for these tests. We
have \(P\oplus U\oplus V\) direct, so
\[
 (P+U)\cap(P+V)=P.
\]
At length \(3t\) both planes contain \(P'\), giving \(P=P'\).
Conversely, whenever \(P=P'\) and \(L\ge3t\), one may extend a
basis of \(P\) by two groups of \(t\) vectors to realize \(U,V\)
and the two line receivers. The choices can be made independently
for each link of the chain.

\begin{proposition}\label{interbounds}
After adjoining three messages which interfere with one another
and have no interference with any other message in either direction,
the graph has the claimed interference bounds and \(\MAIS=3\).
\end{proposition}
\begin{proof}
An occurrence interferes at most once in its original test. In an
outgoing identification it interferes at \(U,V\) and the two line
receivers, and in an incoming identification at the two line
receivers. This gives at most seven uses. Each fresh auxiliary has
at most two such uses. The largest interference sets have size three.

The added triple has no internal side-information arcs and is
acyclic. In an acyclic induced set of four vertices, a sink would
have three interferers in that set. Only a line receiver can have
three. In an ordinary line test the three occurrence messages know
one another. In an identification test \(P'\) and the fresh auxiliary
know each other. Thus in either case the proposed set contains a
directed two-cycle. Larger acyclic sets would contain acyclic
four-element subsets. Finally each occurrence, test, and identification
uses a bounded number of messages and missing arcs.
\end{proof}
\section{Arithmetic in a three-block frame}\label{geometry}

We now specify the logical tests to which the occurrence construction
is applied. Work first at \(L=3t\). Let \(V=F^t\) and identify the
broadcast space with \(V^3\) by a direct triple \(H,K,O\) of
coordinate axes in that order. Use the notation
\[
 [A,B]=\{(Au,Bu,u):u\in V\},\qquad
 X(A)=[A,0],\quad Y(B)=[0,B].
\]
An affine point is required to be direct with \(H,K\). Projection
onto the third axis is then bijective, giving precisely this graph
form. A horizontal wire is an affine point in \(O+H\), enforced by
a line test. Its form is \(X(A)\) for a unique matrix \(A\).

\subsection{Choice of units}

Introduce a horizontal point \(I_*\) and an affine point \(J_*\)
on \(O+K\). Require \(I_*,O,K\) and \(J_*,O,H\) direct.
Writing them \(X(A)\), \(Y(B)\), the last conditions force \(A,B\)
invertible since they measure projections onto \(H,K\), respectively.
Independent changes of basis on the first two axes put them at
\[
 I_*=X(I),\qquad J_*=Y(I).
\]
Use \(O,I_*\) as the constant zero and one wires. Define \(D\)
by intersection of \(H+K\) and \(I_*+J_*\), meaning that it is
a point with both line tests. Indeed
\[
 (u,v,u+v)\in H+K\quad\Longleftrightarrow\quad v=-u ,
\]
so \(D=\{(u,-u,0):u\in V\}\).

Each intersection used below consists of a new point and two line
tests placing it in the indicated pair of planes. All pairs defining
planes are direct. We give the calculations, since a singular factor
or two identical operand values must cause no exception.

\subsection{Copying to the vertical axis}

The operation
\begin{equation}\label{Ycopy}
 Y(A)=(X(A)+D)\cap(O+K)
\end{equation}
uses vectors \((Au+v,-v,u)\) in the first plane. Membership of
the second forces \(v=-Au\), giving the claimed point.
The summands of the first plane are direct by the third coordinate.
The same reasoning makes an affine point direct with either horizontal
or vertical direction at infinity.

\subsection{Sum}

Use a vertical copy of \(B\) and form
\[
 P=(X(A)+K)\cap(Y(B)+H) .
\]
The third coordinate \(u\) determines the first coordinate \(Au\)
in the first plane and the second coordinate \(Bu\) in the second.
Hence \(P=[A,B]\). Intersect \(P+D\) with \(O+H\). Its vectors
have the form
\[
 (Au+v,Bu-v,u).
\]
The second coordinate forces \(v=Bu\), leaving \(X(A+B)\).
This is a binary sum gate even when \(A\) and \(B\) coincide.

\subsection{Ordered product}

Form the direction
\[
 D_A=(J_*+X(A))\cap(H+K)
     =\{(Au,-u,0):u\in V\}.
\]
Indeed \((0,v,v)+(Au,0,u)\) lies in \(H+K\) precisely for
\(v=-u\). The two points defining the first plane are direct
because the second coordinate recovers \(v\), then the third
recovers \(u\). Now set
\begin{equation}\label{ordered}
 X(AB)=(Y(B)+D_A)\cap(O+H).
\end{equation}
The vector \((Av,Bu-v,u)\) lies in \(O+H\) precisely when
\(v=Bu\). This yields \(ABu\) in the first coordinate, fixing
the order of multiplication. Even if \(A=0\) the map
\(v\mapsto(Av,-v,0)\) is injective.

\begin{example}
For \(t=2\) take \(A=E_{12}\) and \(B=E_{21}\), with \(E_{ij}\)
the matrix units. Formula \eqref{ordered} gives \(X(E_{11})\).
Interchanging the inputs instead gives \(X(E_{22})\). Replacing the
order in the second intersection would therefore change an actual
dimension test against the target \(X(E_{11})\).
\end{example}

\subsection{Comparing outputs}

Test equality \(A=B\) by the line test on \(X(A),K,X(B)\).
The precise dimension is
\begin{equation}\label{equals}
 \dim\big(X(A)+K+X(B)\big)=2t+\rk(A-B).
\end{equation}
Indeed the map \((x,y,z)\mapsto x-Az\) has kernel \(X(A)+K\)
and image on \(X(B)\) equal to \(\im(B-A)\).
Use fresh horizontal points for the input variables and evaluate
the circuits in order, retaining every computed output as the
intersection point itself. Constants can be reused. The preceding
calculations prove that each gate has a uniquely determined point
once its inputs are known. The occurrence construction in
Section~\ref{linear} implements all tests, including those with
repeated logical operands.

\begin{proposition}\label{linearupper}
In this graph an assignment of defect \(d\) gives a code of length
\(3t+d\). At length \(3t\) the graph is feasible precisely for an
exact model.
\end{proposition}
\begin{proof}
Embed the evaluated diagram in a fixed \(3t\)-dimensional subspace
of \(F^{3t+d}\), assigning the same point to every occurrence.
The direct triples and all defining intersections hold exactly.
The final line tests have dimension at most \(2t+d\) by
\eqref{equals}. Each fresh receiver can choose any disjoint
\(t\)-space, independently of the others. Extend the identification
links as before and take a direct sum for the added triple.
This verifies \eqref{interference}. The exact converse follows
from identification of copies, frame normalization and the unique
intersections proved above.
\end{proof}

\section{A quantitative converse for linear codes}\label{stability}

Suppose that the constructed graph has a code in ambient dimension
\(3t+d\). We show that its input points determine an assignment
with all residual ranks bounded by \(C_{\cE}d\), uniformly in \(t\)
and the field. Even if \(d\) is large, the estimates below remain
valid, though some then give only trivial bounds. The argument
repairs the geometry of the evaluated circuit. It does not repair
the final equations to exact equality.

\subsection{Bookkeeping for changing subspaces}

For \(t\)-spaces in the same ambient space put
\[
 \rho(P,Q)=t-\dim(P\cap Q).
\]
The triangle inequality follows by intersecting \(P\cap Q\) and
\(Q\cap R\) in \(Q\). Also, if \(\rho(P_i,Q_i)\le e_i\), then
\begin{equation}\label{changerank}
 \left|\dim\sum_iP_i-\dim\sum_iQ_i\right|
 \le \sum_i e_i.
\end{equation}
Both sums contain \(\sum_i(P_i\cap Q_i)\) with codimension bounded
by the right side. For a point \(R\) tested on a plane with
corrected direct summands \(P,Q\), the following form will be useful.
If \(P,Q\) are at distances at most \(c_Pd,c_Qd\) from their
original occurrences and the uncorrected occurrence of \(R\)
is \(R_0\), then
\begin{equation}\label{oneplane}
 t-\dim(R_0\cap(P+Q))\le(1+c_P+c_Q)d .
\end{equation}
This follows from the line receiver's bound \(2t+d\) and
\eqref{changerank}, subtracting \(\dim(P+Q)=2t\).

\subsection{A common representative for occurrences}

At each link \(P,P'\) the spaces \(P,U,V\) in the actual code are
direct. The line tests place \(P'\) inside \(P+U\) and \(P+V\)
up to codimension \(d\) in each. Intersecting these two subspaces
of \(P'\) gives \(\rho(P,P')\le2d\). If the total number of
occurrences is \(m\), take \(a=2m+2\). For each logical point choose
one occurrence as representative. Every occurrence lies at distance
at most \(ad\) from that representative.

For an intended direct triple the occurrences in its two tests were
\(P_1,P_2,Q,R\). The actual sum \(P_1+Q\) has dimension \(2t\),
and \(R\) is disjoint from \(P_2+Q\). Since
\(\rho(P_1,P_2)\le ad\), the sum \(P_2+Q+R\) has dimension at least
\(3t-ad\). Replacing all three by representatives yields at least
\(3t-4ad\). A line test on representatives has sum dimension at
most \(2t+(1+3a)d\).

\subsection{A direct frame and affine inputs}

Choose a basis of the sum of the three frame representatives from
their three individual bases, retaining these independent vectors
in their original groups. The total deficit from \(3t\) is at most
\(4ad\). Extend the retained vectors to a direct triple of \(t\)-spaces
in the ambient space. Each changed frame point is within \(4ad\) of
its representative. Call their direct sum \(W\), of codimension \(d\).
The frame points are now within \(5ad\) of every occurrence.

We give explicit bounds for all horizontal inputs, \(I_*\) and
\(J_*\). Let \(R_0\) be the representative of one of them. The direct
triple with \(H,K\) and the line test with the appropriate two axes
give, after the frame change,
\begin{align*}
 \dim(R_0+H+K)&\ge3t-12ad,\\
 \dim(R_0+O+H)&\le2t+(1+11a)d
\end{align*}
in the horizontal case. Exchange \(H,K\) in the second bound in the
vertical case. Thus \(R_0\) has intersection of codimension at most
\((1+11a)d\) with its required coordinate plane, which already lies
in \(W\). The kernel of the third projection on this intersection
has dimension at most \(12ad\), by the first bound. Retain a
complement of this kernel and extend the resulting partial linear map
from the third axis to obtain a graph on all of \(F^t\).
The corrected horizontal or vertical graph lies at distance at most
\[
 hd,\qquad h=1+23a
\]
from its representative. No arbitrary truncation of the ambient space
is required.

For \(I_*=X(A)\) we also have the intended direct triple with \(O,K\).
After these corrections its dimension is at least
\(3t-(12a+h)d\). Hence \(\rk A\ge t-(12a+h)d\). Retain \(A\)
on a complement of its kernel and extend those values to an
isomorphism by completing a basis in the range. The graph changes by
at most \((12a+h)d\). The argument for \(J_*\) exchanges the axes.
Normalize these two units by a change of bases in \(W\), extending
that change arbitrarily to an invertible map of the ambient space.
All distances and dimensions are preserved. The common constant
\[
 c_0=13a+2h
\]
now bounds the distances, in units of \(d\), from the corrected frame,
unit and input points to all of their original occurrences.

\subsection{Evaluating the circuit with controlled error}

Suppose a point is defined by intersecting the planes \(P+Q\) and
\(R+S\), whose four defining points have already been corrected.
Let \(c_P,c_Q,c_R,c_S\) be distance constants to all occurrences.
The exact intersection of the corrected planes is a \(t\)-space
by Section~\ref{geometry}. By \eqref{oneplane} and the distance to a
representative, that representative of the new point lies in the
first plane up to codimension
\((1+c_P+c_Q+a)d\), and analogously for the second. Intersect the
retained parts. The distance from the representative to the exact
intersection is bounded by the sum of those codimensions. Returning
to arbitrary occurrences, use the new constant
\begin{equation}\label{newconstant}
 2+3a+c_P+c_Q+c_R+c_S .
\end{equation}
This applies first to \(D\) and then to every direction, vertical
copy and computed point in topological order. Coinciding values do
not affect the plane calculations.

For a final equality with corrected wires \(X(A),X(B)\), use the
line bound and \eqref{changerank} for all three corrected points.
Equation \eqref{equals} yields
\[
 \rk(A-B)\le(1+c_{X(A)}+c_K+c_{X(B)})d .
\]
Take the maximum of these constants and one. This is a computable
constant for the given circuit, independent of the field and width.

\subsection{Signed expressions}\label{negative}

For precision about negative wires, replace every expression \(E\)
by a pair of subtraction-free expressions \(E_+,E_-\) with
\(E=E_+-E_-\). Use \((X,0)\) for a variable, add components for
a sum, swap them for negation, and for multiplication use
\[
 (AB)_+=A_+B_++A_-B_-,\qquad
 (AB)_-=A_+B_-+A_-B_+ .
\]
This preserves order. Compute constants by doubling and addition on
their binary digits. Test \(E=F\) by
\(E_++F_-=F_++E_-\). The two residual matrices agree exactly.
With shared subexpressions this costs only a constant factor in the
number of arithmetic gates, counting the bits of integer constants.
This version avoids any need to propagate errors through putative
negative wires chosen independently.

\begin{proof}[Proof of Theorem~\ref{linearreal}]
Use the signed conversion, Proposition~\ref{linearupper}, and the
distance estimates above applied with \(d=b_F(G_3(\cE),t)-3t\).
The interference bounds and vertex count follow from
Proposition~\ref{interbounds} and the bounded number of tests per gate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{linmain}]
Use \(G_3(\cE_M^+)\). Equations \eqref{sandwich} and
Proposition~\ref{spare} make the cost exactly \(3t\) for a model and
\(3t+1\) otherwise by integrality. Theorem~\ref{dimensions} gives the
cutoffs, and the limiting rate follows. For the common-width alternatives
take \(G_3(\cE_\Gamma^+)\) and apply Lemma~\ref{quotient}.
\end{proof}
\section{Comparing limiting linear cost with three}\label{limiting}

Finite attainment and asymptotic comparison have different logical
forms. A witness to finite attainment is a finite table. In contrast,
a sequence of codes with cost \(3t+o(t)\) need not produce any exact
model. We now use a modification of the transition equations to make
the existence of that sequence equivalent to a nonhalting computation.

\subsection{A forbidden state}

Take a deterministic machine \(M_0\) on blank input with all counters
initially zero. Arrange that there is a unique start state with no
incoming edge and an unconditional first step to the original entry
state, so halt cannot occur at time zero. Let \(\mathcal B_{M_0}\)
be the active equations from Section~\ref{program} with the following
changes.
\begin{enumerate}
\item Omit the characteristic-counting phase and the additive
register. Keep the clock, parameter, multiplicative counters and all
their guards.
\item Keep the two transition maps per branch and the start fraction
\eqref{fraction}. Use the whole space as active space, with no
padding.
\item Impose \(Q_{\mathrm{halt}}=0\).
\end{enumerate}
Do not append the shift system. In this setting every finite-dimensional
model over a finite field would eventually reach a clock return or the
forbidden state. We need precise information about small residuals.

\begin{theorem}[Forbidden halt]\label{forbidden}
The system \(\mathcal B_{M_0}\) satisfies the following alternatives.
\begin{enumerate}
\item If \(M_0\) runs forever, then for every finite field \(F\),
\[
 \inf_{t\ge1}\frac{\delta_F(\mathcal B_{M_0},t)}{t}=0 .
\]
\item If \(M_0\) halts, there is an integer \(K\ge1\) such that
\[
 \delta_F(\mathcal B_{M_0},t)\ge t/K
\]
over every field and width. A value of \(K\) can be found effectively
given that the machine halts.
\end{enumerate}
\end{theorem}

\subsection{Finite prefixes of an infinite trajectory}

Suppose the machine never halts. For a fixed finite \(F\) and
\(n\ge1\) choose a finite extension of degree \(r\) with an element
\(u\) of order greater than \(n\). Follow the first \(n\) transitions.
At time \(j\), \(0\le j\le n\), put a scalar block of dimension
\(2^{n-j}\) over the extension. All guards hold since the clock has
not returned. Define the projections and coordinate matrices as in
the proof of Theorem~\ref{dimensions}.

For every time \(j<n\) the two step maps together can be an
isomorphism onto two copies of the next block. Set the maps on
the last block to zero, even though its branch is nonterminal.
Define reverse maps by the inverse isomorphisms, extended by zero
outside the corresponding target blocks. Distinct steps of a
given branch still have disjoint target blocks. These choices meet
the transition support and intertwining equations exactly.
The only error in \eqref{joint} is the missing identity on the
last block, of rank one over the extension. In particular if the
last branch also occurred earlier, the error on its full branch
projection is still rank one.

The full dimension \(2^{n+1}-1\) is less than twice the start
dimension, so \eqref{fraction} holds. The forbidden state is absent
from the prefix. Restricting scalars to \(F\) gives
\begin{equation}\label{prefix}
 t_n=r(2^{n+1}-1),\qquad
 \frac{\delta_F(\mathcal B_{M_0},t_n)}{t_n}
    \le \frac{1}{2^{n+1}-1}.
\end{equation}
The field extension changes the absolute rank of the error. This is
why the displayed construction gives vanishing normalized error
without claiming a one-symbol bound.

\subsection{A ring argument for the halting case}

We will prove an algebraic assertion for directly finite rings. A unital
ring is directly finite if \(XY=I\) implies \(YX=I\) for all ring
elements. If the machine halts the forbidden system will have no
model in any nonzero directly finite ring. This avoids passing to limits or assuming diagonalizability
in approximately satisfying matrices. Recall that \(P\) denotes
the start projection. All powers of \(U\) commute with \(P\).
We say that \(U^j-I\) is left invertible on the start if there is
an element \(D_j\) such that
\begin{equation}\label{leftclock}
 D_j(U^j-I)P=P.
\end{equation}
We can always replace \(D_j\) by \(PD_jP\) when this holds.

Let \(s_j\) and \(h_i(j)\) be the state and counter values of the
ordinary run at time \(j\). Then \(0\le h_i(j)\le j\). The clock
equations let us construct, for each time reached by the machine,
a finite column of products of transition maps from the start
to that time. We state the algebraic identities explicitly.

\begin{lemma}\label{paths}
In a putative directly finite ring model there exist, for each reached time
\(j\), finitely many \(M_\alpha,B_\alpha\) with
\begin{align}
 M_\alpha&=Q_{s_j}M_\alpha P,\qquad
 \sum_\alpha B_\alpha M_\alpha=P,\label{paths1}\\
 UM_\alpha&=M_\alpha U,\qquad CM_\alpha=M_\alpha U^j,\label{paths2}\\
 Z_i M_\alpha&=M_\alpha U^{h_i(j)}\quad\text{for every }i .
 \label{paths3}
\end{align}
In addition \eqref{leftclock} holds for all positive times through
\(j\).
\end{lemma}
\begin{proof}
At time zero use the single pair \(M=P,B=P\). The coordinate identities
are the initial equations. There is no clock inverse to check yet.

Suppose the identities hold at time \(j\) before halt. We show the
images are supported on the actual branch \(b\) of state \(s_j\).
An unconditional branch needs no check. For a tested counter let
\(a=h_i(j)\). When \(a=0\), equation \eqref{paths3} gives
\((Z_i-I)M_\alpha=0\). The projection \(P_{b'}\) for the nonzero
branch commutes with this guard. Applying the inverse of the guard
in that corner gives \(P_{b'}M_\alpha=0\). When \(a>0\), use the
already established \(D_a\), since \(a\le j\). For \(b'\) now the
zero branch, let \(Y=P_{b'}M_\alpha\). Then
\[
 0=(Z_i-I)Y=Y(U^a-I)=(U^a-I)Y .
\]
The last equality follows from commutation with \(U\). We have \(Y=YP\).
To see that a corner is again directly finite, add \(I-P\)
to the two corner elements in a one-sided inverse identity,
reverse the order in the ambient ring and compress by \(P\).
Thus \((U^a-I)PD_a=P\) with \(D_a=PD_aP\).
Multiplying \(Y(U^a-I)=0\) on the right by \(PD_a\) gives
\(Y=0\). This excludes the wrong branch in both cases.
Since the state projection is the sum of its branches,
\(P_bM_\alpha=M_\alpha\).

Now take
\[
 M'_{\alpha l}=L_{bl}M_\alpha,\qquad
 B'_{\alpha l}=B_\alpha R_{bl}\qquad(l=1,2).
\]
Equation \eqref{joint} gives
\(\sum_{\alpha,l} B'_{\alpha l}M'_{\alpha l}=P\).
The support equations place the column in \(Q_{s_{j+1}}\).
Apply \eqref{intertwine}. For instance
\[
 CM'_{\alpha l}=L_{bl} CU M_\alpha
                =M'_{\alpha l}U^{j+1}.
\]
An increment gives the corresponding identity for \(Z_i\) by
multiplying by \(U\). A guarded decrement uses \(U^{-1}\), which
commutes with \(M_\alpha\) because \(U\) is a unit commuting with
it. Unchanged counters keep their equations.

The next state is not the start. Sum its branchwise inverses of
the guard \(C-I\) to obtain an element \(V\) satisfying
\(V(C-I)Q_{s_{j+1}}=Q_{s_{j+1}}\). Consequently
\begin{align*}
 P&=\sum_{\alpha,l} B'_{\alpha l}V(C-I)M'_{\alpha l}\\
  &=\left(\sum_{\alpha,l} B'_{\alpha l}V M'_{\alpha l}\right)
       (U^{j+1}-I)P .
\end{align*}
This proves the next start inverse. It also explains why the
nonreturn guard must cover every nonstart state. The induction
is complete.
\end{proof}

If the computation reaches halt then \eqref{paths1} gives
\(P=0\), since \(Q_{\mathrm{halt}}=0\). Equation \eqref{fraction}
gives \(I=0\). Only inverses
obtained through time \(j\) enter the decision at time \(j\).

\subsection{From the contradiction to an effective gap}

A finite algebraic derivation of this kind yields a uniform rank
estimate. We include the details because an exact contradiction in
finite matrix algebras alone would be insufficient, as the shift
example shows.

\begin{lemma}[Rank cost of a derivation]\label{cost}
Suppose an identity in ring expressions is deduced from finitely
many equations by ring identities, substitution of equals into
sums and products, transitivity, symmetry, and the rule
\[
 XY=I\ \Longrightarrow\ YX=I .
\]
Then a computable nonnegative integer \(k\), obtained from the
derivation, bounds the rank of its residual by \(k\) times the
maximum input defect for every square matrix assignment over every
field.
\end{lemma}
\begin{proof}
Give a defining equation cost one, a ring identity cost zero, and
add costs under transitivity and addition. Negation and symmetry
leave the cost unchanged. For products use
\[
 AB-A'B'=(A-A')B+A'(B-B'),
\]
so that costs again add. In particular a substitution into several
occurrences can be expanded one occurrence at a time. For the
direct finiteness rule observe that \(Y\) induces a bijection
\(\ker(XY-I)\to\ker(YX-I)\) with inverse \(X\). Thus the residual
ranks agree exactly. Use the same cost after the rule. Induction
gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{forbidden}]
The nonhalting case is \eqref{prefix}. In the halting case expand
Lemma~\ref{paths} for the finite computation through halt. Every
intermediate symbol for a column entry, inverse on the start, or
sum of guard inverses abbreviates a ring expression in the defining
variables. The only reversal of a one-sided inverse uses the explicit
corner calculation in the proof. Thus the derivation of \(I=0\)
is of the kind in Lemma~\ref{cost}. Its rank cost \(K\) gives
\(t\le K\delta_F(\mathcal B_{M_0},t)\). One may also find such a
cost by enumerating finite derivations from the equations until
one yields \(I=0\). The rules are effective, with ordinary ring
identities checked by expansion into signed sums of words. The
preceding proof guarantees termination for a halting machine.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{asym}]
Take \(G_3(\mathcal B_{M_0})\). Its cost is between \(3t\) and \(4t\)
by Theorem~\ref{linearreal}. In the nonhalting case the upper bound
in \eqref{sandwich} on the widths \eqref{prefix} gives
\(\beta_F=3\) for every finite field. In the halting case the lower
bound gives
\[
 \beta_{\mathrm{lin}}\ge3+(K C_{\mathcal B_{M_0}})^{-1}>3.
\]
A computably enumerable separator as in the theorem would enumerate
the nonhalting machines by taking its preimage under the graph
construction. Since the halting machines are enumerable, this would
decide halting.
\end{proof}

The proof yields an effective estimate after observing a halt.
It does not give an algorithm deciding whether to wait for one.
No stability assertion about arbitrary nonlinear encoders is used.

\subsection{The threshold two}\label{alignment}

We recall the alignment test at symmetric rate \(1/2\)
\cite{MCJ} in our conventions. Generate an equivalence relation on
messages by identifying each pair of members of each \(D_i\).
Call it a conflict if some \(i\) has a member of its own class
in \(D_i\).

\begin{proposition}\label{twocost}
If there is no conflict, \(\beta_F\le2\) over every finite field,
with a finite attaining code of length at most \(2t\) for some
positive width over each field. With a conflict,
\(\beta_{\mathrm{lin}}>2\).
\end{proposition}
\begin{proof}
In the first case take a sufficiently large extension and assign one
distinct one-dimensional subspace in a two-dimensional space to each
class. All interferers of a receiver, if present, use the same line,
different from the receiver's line. Restrict scalars to the original
field and apply \eqref{interference}.

With a conflict take a path of length \(k\ge1\) of co-interfering
pairs joining \(i\) to \(j\in D_i\). The spaces \(P_i,P_j\) are
disjoint, so \(L\ge2t\). Every pair along the path spans at most
\(L-t\) dimensions by the receiver for which it interferes.
Its distance \(\rho\) is therefore at most \(L-2t\). The triangle
inequality gives \(t\le k(L-2t)\). This is a field-independent
positive gap.
\end{proof}

For a nonempty graph cost at most one is equivalent to empty
interference at every receiver, since even one interfering pair
requires disjoint spaces. The empty graph has cost zero.
Consequently three is the least nonnegative integer threshold at
which the limiting linear comparison is undecidable.
\section{Prescribing the successful widths}\label{monoids}

A prime spectrum forgets everything about widths once any width
succeeds. We now keep the widths. In contrast with the computation
construction, which produced final intervals, different congruence
classes of widths can behave differently forever.

For a graph \(G\) with \(\MAIS(G)=k\) write
\begin{align*}
 W_b(G)&=\{0\}\cup\{t\ge1:\ell_b(G,t)=kt\},\\
 W_F^{\mathrm{lin}}(G)&=\{0\}\cup\{t\ge1:b_F(G,t)=kt\}.
\end{align*}
These are additive submonoids of \(\NN_0=\{0,1,\ldots\}\) by
Section~\ref{prelims}. The zero in this definition is a convention
and carries no information about attainment.

\begin{theorem}\label{finiteprescriptions}
Fix a finite list of distinct primes and an additive submonoid
\(M_p\subseteq\NN_0\) at each listed prime. Choose a default
submonoid for every other prime. There exist graphs \(G,L\) with
\(\MAIS(G)=4\), \(\MAIS(L)=3\) and the following properties.
\begin{enumerate}
\item For every base \(b\ge2\),
\[
 W_b(G)=\{t\ge0:t v_p(b)\in M_p\text{ for all }p\mid b\}.
\]
In particular \(W_p(G)=M_p\) for every prime.
\item Over every finite field \(F\) of characteristic \(p\),
\(W_F^{\mathrm{lin}}(L)=M_p\).
\item The costs at all unsuccessful widths are \(4t+1\) for \(G\)
and \(3t+1\) for \(L\) under the respective conventions. The graph
\(L\) satisfies the interference bounds of Theorem~\ref{linmain}.
\end{enumerate}
The construction is effective given finite generating lists.
\end{theorem}

\subsection{Finite generating lists}

If an additive submonoid \(M\) contains a positive integer, let \(d\)
be the least such integer. For each nonzero residue class modulo
\(d\) occupied by \(M\), take its least element \(r_i\) in \(M\).
Then \(d\) and these \(r_i\) generate \(M\). Indeed every other
member in such a class differs from \(r_i\) by a nonnegative multiple
of \(d\). The zero submonoid uses an empty generating list. This
elementary description implies eventual periodicity of membership for
each fixed graph and base. It does not give a uniform algorithm for
extracting generators from a graph. Even deciding whether a positive
generator is present would contradict Theorem~\ref{complexity}.

\subsection{Using matrix units}

For positive generators \(d_1,\ldots,d_s\) use a family of variables
\(E^i_{ab}\) with \(1\le a,b\le d_i\) for each \(i\).
Impose
\begin{equation}\label{matrixunits}
 E^i_{ab} E^j_{cd}=
 \begin{cases}
 E^i_{ad}&i=j,\ b=c,\\
 0&\text{otherwise},
 \end{cases}
 \qquad
 \sum_{i=1}^s\sum_{a=1}^{d_i}E^i_{aa}=I .
\end{equation}
The empty list means \(0=I\).

\begin{lemma}
Over every field the positive model dimensions of \eqref{matrixunits}
are exactly the positive members of \(M\).
\end{lemma}
\begin{proof}
The diagonal idempotents give a direct sum decomposition because they
sum to the identity and multiplying a putative relation by one of
them extracts its own component. In family \(i\) the maps
\(E^i_{ab}\) and \(E^i_{ba}\) restrict to inverse isomorphisms
between the \(b\)-th and \(a\)-th summands. Their common dimension
is some \(m_i\ge0\). The full dimension is \(\sum_i d_i m_i\).
Conversely, for each term take \(m_i\) copies of the standard
\(d_i\)-dimensional matrix-unit action, extending the variables of
other families by zero. Their direct sum satisfies the equations.
\end{proof}

To select the monoid by characteristic, introduce pairwise orthogonal
idempotents \(P_p\) for the listed primes and \(P_*\) for the
default, summing to the identity. In each corner use the corresponding
matrix-unit equations. Require
\[
 pP_p=0\quad(p\text{ listed}),\qquad
 \left(\prod_{p\text{ listed}} p\right) P_*
 \text{ invertible in the corner }P_* .
\]
The empty product is one. In listed characteristic all other listed
projections vanish, and the default vanishes because a zero scalar
can be invertible only in the zero corner. In every other positive
characteristic all listed projections vanish. The remaining projection
in each case is the identity.

\begin{proof}[Proof of Theorem~\ref{finiteprescriptions}]
Call the selected system \(\cE\). Its positive dimensions at each
finite field have just been determined. Use
\(G=G_4(\cE^+)\) and \(L=G_3(\cE^+)\). Apply
Corollary~\ref{packing} and Theorem~\ref{linearreal} with
Proposition~\ref{spare}.
\end{proof}

\begin{corollary}
At any one prescribed base \(b\), the possible sets \(W_b(G)\)
under the unrestricted one-symbol promise at four are exactly all
additive submonoids of \(\NN_0\). The corresponding conclusion at
three holds for \(W_F^{\mathrm{lin}}(L)\) over any one prescribed
finite field.
\end{corollary}
\begin{proof}
For a target \(M\) and each \(p\mid b\), prescribe
\(M_p=v_p(b)M\). Multiplication by the positive integer \(v_p(b)\)
is injective, giving the desired criterion. For the linear case
choose \(M\) as the default with no listed primes. Necessity was
proved by concatenation.
\end{proof}

\begin{example}
Take \(M_2=\langle4,7\rangle\), \(M_3=3\NN_0\) and zero default.
At base \(12\) the conditions are \(2t\in\langle4,7\rangle\)
and \(3\mid t\). Even elements of \(\langle4,7\rangle\) have
an even coefficient of \(7\), so the first condition becomes
\(t\in\langle2,7\rangle\). The first success is \(6\), and the
successful positive widths are \(6,9,12,15,\ldots\).
At \(t=3\) the divisibility by three holds but the first condition
fails. At base \(60\) the prime \(5\) excludes all positive widths.
\end{example}

The finite-list result does not classify arbitrary infinite families
of width monoids. For a fixed graph and fixed width, acceptance must
be uniformly decidable as the prime varies by the finite search.
This imposes a compatibility requirement beyond separate additivity.

\section{An exponential first width with a short description}
\label{tower}

The matrix-unit specification can be large in a requested generator.
At binary powers a tower of quadratic extensions gives a linear-size
description in the exponent. Its field construction uses the
self-reciprocal transformation \(x\mapsto x+x^{-1}\) studied in
\cite{MG}.

\begin{theorem}\label{towerthm}
For every \(a\ge0\) put \(N=2^a\). There are graphs \(G,L\) on
\(O(a+1)\) vertices with \(\MAIS=4,3\), respectively, for which
\begin{align*}
 \ell_{2^f}(G,t)&=4t+\mathbf1_{\{N\nmid ft\}},\\
 b_{\FF_{2^f}}(L,t)&=3t+\mathbf1_{\{N\nmid ft\}}
\end{align*}
for every \(f,t\ge1\). In particular the first binary success
has width \(2^a\).
\end{theorem}

\subsection{A quadratic tower}

For a field of order \(2^d\), denote the absolute trace by
\(\operatorname{Tr}_d(z)=\sum_{i=0}^{d-1}z^{2^i}\).
The map \(z\mapsto z^2+z\) has kernel \(\{0,1\}\).
Its image lies in the trace kernel since squaring preserves trace.
The trace polynomial has degree \(2^{d-1}<2^d\) and is nonzero, so
trace is a nonzero linear functional to \(\FF_2\). Comparing
dimensions gives equality of the image and the trace kernel.

Starting from \(x_a=1\) in \(\FF_2\), adjoin successively a root
\(x_j\) of
\[
 T^2+x_{j+1}T+1=0\qquad(j=a-1,\ldots,0).
\]
If \(y=x_{j+1}\) and both \(y,y^{-1}\) have absolute trace one
in the field constructed so far, this polynomial is irreducible since
putting \(T=yz\) would give \(z^2+z=y^{-2}\) whose right side
has trace one. The two roots are inverses, with relative trace
\(y\). Thus in the extension both roots have absolute trace one,
by transitivity of trace. The induction starts in \(\FF_2\).
The final field has degree \(N\) over \(\FF_2\).

\subsection{Why arbitrary matrix solutions force the full degree}

Impose just the equations
\begin{equation}\label{towerrel}
 X_a=I,\qquad
 X_jY_j=Y_jX_j=I,\qquad X_{j+1}=X_j+Y_j\quad(0\le j<a).
\end{equation}
In a positive-dimensional binary matrix solution, the unital algebra
generated by \(X_a\) is \(\FF_2\). Inductively suppose the matrices
from \(X_{j+1}\) onward generate the field of the tower already
constructed, including all available inverses at these levels.
The matrix \(X_j\) commutes with \(X_{j+1}\) by \eqref{towerrel}.
It then commutes with the later matrices by repeatedly using that a
commuting matrix also commutes with the inverse of an invertible
matrix. Consequently evaluation at \(X_j\) defines a homomorphism
from the polynomial algebra over the existing field. It kills
\(T^2+X_{j+1}T+I\), giving a unital map from the quadratic field
extension. Since the matrix identity is nonzero the map is injective.
Its image contains \(Y_j=X_{j+1}-X_j\) as well. This completes the
induction without any simultaneous diagonalization assumption.

The action of the resulting field makes the original binary space
a vector space over \(\FF_{2^N}\). Therefore \(N\) divides its
binary dimension. Conversely multiplication by the constructed
elements on copies of this field gives solutions at all dimensions
divisible by \(N\).

Over \(F=\FF_{2^f}\), restricting scalars to \(\FF_2\) yields the
necessary condition \(N\mid ft\). Conversely let
\(e=N/\gcd(N,f)\). The field \(\FF_{2^{fe}}\) contains a copy of
\(\FF_{2^N}\) and has degree \(e\) over \(F\). Multiplication gives
an \(F\)-linear model of width \(e\). Since \(N\mid ft\) is equivalent
to \(e\mid t\), direct sums prove sufficiency.

\begin{proof}[Proof of Theorem~\ref{towerthm}]
Apply Proposition~\ref{spare} to \eqref{towerrel}. The unrestricted
construction uses the binary dimension \(ft\) and the linear one
uses the just proved extension-field condition. Each transformation
has linear output size in vertices in the number of gates, and
\eqref{towerrel} has \(O(a+1)\) gates.
\end{proof}

For instance \(a=4\) gives first binary width \(16\).
Over an alphabet of size \(2^6\) the first width drops to eight.
At size \(2^{16}\) a single letter suffices. In this family the
extension degree and message width enter only through their product,
unlike the cutoffs of Section~\ref{cutoff}.
\section{Transfers at unchanged message width}\label{transfers}

We give two consequences in different coding models. General
relationships between network coding and index coding are treated
in \cite{ESG,EEL}. Here we specify the networks and descriptions
explicitly to retain the width and a possible penalty of just one
symbol.

\subsection{A central bundle of links}

Start with a directed single-unicast instance \(G\). Source \(i\)
has word \(X_i\) of width \(t\) in base \(b\), destined for sink \(i\).
Give it a link of capacity \(t\) to its own splitter. The splitter
has a link of capacity \(t\) to a central encoder and one of that
capacity to each sink \(j\) for which \(j\to i\) is a side-information
arc. The central encoder has a bundle of aggregate capacity \(L\)
to a distributor, which in turn has a bundle of capacity \(L\) to
each sink. These are the only links. All capacities are in base-\(b\)
symbols. A bundle can be any fixed partition of its total capacity
into parallel links.

\begin{proposition}\label{network}
The least feasible \(L\) for exact recovery is \(\ell_b(G,t)\).
With linear internal encoders over \(F\) and arbitrary exact decoders
it is \(b_F(G,t)\).
\end{proposition}
\begin{proof}
Forward source words, use the index encoder on the central bundle,
copy its transcript to all sinks, and use the index decoders.
Conversely the transcript entering the distributor is a function
of all source words. Broadcast it. Each index receiver computes
its distributor output from this transcript, and can compute each
of its side-link values from a known word. Applying the sink decoder
recovers the required word. Linear internal encoders give a linear
central transcript.
\end{proof}

Take \(k\) central links of length \(t\) and the same capacities
on each outgoing bundle, with \(k=4\) in the unrestricted construction
and \(k=3\) in the linear construction. The symmetric source rate
one across the input links is an upper bound by the cut at any one
source. At link length \(t\ge2\), source width \(t-1\) always works
on the one-symbol families because
\(k(t-1)+1\le kt\). Thus the symmetric rate has supremum one. At
full width, feasibility is exactly attainment for the underlying
graph. In every negative finite-width case one additional symbol at
the central bundle and at each outgoing bundle suffices. These
claims concern the specified network architecture and exact
decoding, without an assumption that the splitters forward
uncoded copies in the converse.

\subsection{Common and arc descriptions}

Here a single encoder sees all words and supplies a common
description \(Y_0\) and a separate description \(Y_{ij}\) for
each side-information arc \(i\to j\) of \(G\). The decoders
receive specified subsets of descriptions. We use the following
exact demands.
\begin{itemize}
\item A singleton decoder for \(i\to j\) must recover \(X_j\) from
\(Y_{ij}\) alone.
\item Receiver \(i\) must recover \(X_i\) from \(Y_0\) and the entire
row \((Y_{ij}:i\to j)\), with no side information.
\end{itemize}
Every description has a fixed integer length, possibly zero, and
their lengths are charged separately, including identical contents.
Let \(a\) be the number of arcs and write \(D_b(G,t)\) for the
least sum length. Write \(D_F^{\mathrm{lin}}(G,t)\) for the minimum
with linear description maps over \(F\) and arbitrary decoders.

\begin{proposition}[Linear row reduction]\label{linearrows}
For every \(G\),
\[
 D_F^{\mathrm{lin}}(G,t)=at+b_F(G,t).
\]
\end{proposition}
\begin{proof}
Use the required word on each arc and the index broadcast as
common description. For the lower bound let \(\ell_{ij}\) be the
length of an arc description. Since its receiver recovers \(X_j\),
the kernel of its linear map is contained in the kernel of that word
projection. Hence its row space contains the \(t\) coordinate forms
of \(X_j\). Extend those forms to a basis of the row space by at most
\(\ell_{ij}-t\) more forms. Broadcast all these added forms for all
arcs, together with the common description. The index receiver at
\(i\) knows the \(X_j\)'s for its row and can reconstruct all its
arc descriptions. Its row decoder now recovers \(X_i\).
\end{proof}

For arbitrary descriptions the partition of possible arc values by
the decoded word can have unequal parts. The preceding row argument
has no direct analogue at a general cost. At equality in the acyclic
bound, however, there is a counting argument that forces the
required equal parts.

\begin{theorem}[Nonlinear equality transfer]\label{nonlinearrows}
If \(k=\MAIS(G)\) then
\[
 (a+k)t\le D_b(G,t)\le at+\ell_b(G,t).
\]
Moreover \(D_b(G,t)=(a+k)t\) if and only if
\(\ell_b(G,t)=kt\). Thus whenever
\(\ell_b(G,t)\in\{kt,kt+1\}\), the upper bound is exact.
\end{theorem}

\begin{proof}
The upper bound again sends each required word and the index
broadcast. For the converse let \(A\) be an acyclic induced set of
size \(k\). Take independent uniformly distributed source words,
and measure entropy in base \(b\). Write \(\ell_0,\ell_{ij}\) for
the fixed lengths. Every arc description determines \(X_j\), so
\begin{equation}\label{entropyarc}
 H(Y_{ij}\mid X_j)=H(Y_{ij})-t\le\ell_{ij}-t.
\end{equation}
In particular all the right sides are nonnegative.

Order the vertices of \(A\) by successive removal of sinks. Begin
with \(X_{A^c}\) known. Reveal the common description and next the
arc rows of vertices in this sink order. When row \(i\) is revealed
each \(X_j\) with \(i\to j\) is already known, either outside \(A\)
or by an earlier row decoder. After revealing the row we can recover
\(X_i\). Denote the full sequence of descriptions revealed by
\(\mathcal Y\). Therefore
\begin{align}
 kt&=H(X_A\mid X_{A^c})\le H(\mathcal Y\mid X_{A^c})\nonumber\\
   &\le \ell_0+\sum_{i\in A,\ i\to j}H(Y_{ij}\mid X_j)
    \le \ell_0+\sum_{i\to j}(\ell_{ij}-t).
 \label{entropyrows}
\end{align}
The middle inequality uses the chain rule and the fact that each
conditioning history determines the corresponding \(X_j\).
This proves the lower bound.

Suppose equality holds at total length \((a+k)t\). Every term
\(\ell_{ij}-t\) for \(i\notin A\) must vanish, and every arc in a
revealed row has equality in \eqref{entropyarc}. Thus every arc
has \(H(Y_{ij})=\ell_{ij}\), since even the remaining arcs have
entropy at least \(t\). Each arc is uniform on all \(b^{\ell_{ij}}\)
strings. As its decoder outputs a uniform word, the subset of
strings assigned to each \(X_j=x\) has precisely \(b^{\ell_{ij}-t}\)
elements.

For each arc and word fix a bijection from that subset to words
of length \(\ell_{ij}-t\). The original encoder can broadcast the
common description and these indices for every arc in a total of
\(kt\) symbols. Receiver \(i\) in the index instance knows \(X_j\)
on each outgoing arc, so it inverts the chosen bijections and
applies its row decoder. Every input tuple had positive probability
under the auxiliary distribution, and the construction works on
all tuples. This yields \(\ell_b(G,t)=kt\) by Lemma~\ref{mais}.
The reverse implication follows from the bounds. Finally all costs
are integers, proving the one-symbol assertion.
\end{proof}

\begin{corollary}\label{descspectra}
The unrestricted description systems derived from Theorem~\ref{main}
have total length \((a+4)t\) or \((a+4)t+1\). The primes at which
the lower cost ever occurs can be any computably enumerable set.
The first successful width is exactly \eqref{basewidth}. The common
width dichotomy of Theorem~\ref{common} also transfers. For linear
descriptions the corresponding assertions at \(a+3\) follow from
Proposition~\ref{linearrows}.
\end{corollary}

Here the threshold includes the number of arcs, which varies across
graphs. For a single fixed graph with an undecidable prime spectrum
it is an explicitly determined integer. The argument at equality
uses the singleton demands essentially. Without them the conditional
entropy reduction in \eqref{entropyarc} would no longer follow.

\section{Consequences and open questions}\label{questions}

\subsection{Extension fields on the same graph}

We have used the nonlinear converse to force prime-field dimension
conditions. With a linear encoder the very same graph admits a
sharper conclusion. This lets us compare two classes of encoders on
the same instance and the same alphabet at every width.

\begin{proposition}[Linear converse on four outputs]\label{exactfour}
For a finite field \(F\) and positive width \(t\),
\[
 b_F(G_4(\cE),t)=4t
 \quad\Longleftrightarrow\quad t\in\cD_F(\cE).
\]
\end{proposition}
\begin{proof}
Sufficiency follows from \eqref{fourapprox} and the acyclic bound.
Suppose an \(F\)-linear encoder of length \(4t\) exists and use the
fiber of broadcast zero. For the direct sum of the four output
spaces the restriction of the encoder is injective by the output
receiver rules. Its source and target both have dimension \(4t\),
so the restriction is invertible. Consequently the vector of the
four functions \(f_i\) is linear in all input messages, obtained
by applying the negative of this inverse to the input part of the
encoder.

Take the zero inputs for base. Every unary value is now an
\(F\)-linear function of its input. Every bijective change to unary
coordinates is \(F\)-linear with linear inverse. In particular the
operation defined in the three-direction proof is ordinary vector
addition, because the joint output of two independently varying
inputs is the sum of their unary values. The identity edges identify
the first three spaces by linear isomorphisms, and every recovered
edge map is \(F\)-linear. All of Section~\ref{recover} now takes
place in \(M_t(F)\). The first assertion of
Lemma~\ref{restricted} gives the original matrix solution.
\end{proof}

\begin{corollary}[Exact lengths over a prime power]\label{samegraph}
For the graph \(G\) of Theorem~\ref{main}, let \(p\in S\), put
\(r=r_p(T)\), \(s=s_T(m_T)\) and let \(f\ge1\). Then
\begin{align*}
 \ell_{p^f}(G,t)&=4t+\mathbf1_{\{t<\ceil{rs/f}\}},\\
 b_{\FF_{p^f}}(G,t)&=4t+\mathbf1_{\{t<s\ceil{r/f}\}} .
\end{align*}
If \(p\notin S\), both lengths are \(4t+1\) at every width.
\end{corollary}
\begin{proof}
The first formula is \eqref{master}. For the second combine
Proposition~\ref{exactfour}, the one-symbol upper bound over all
fields from Proposition~\ref{spare}, and \eqref{extensionwidth}.
The same arguments with empty dimension sets cover nontermination.
\end{proof}

For example at \(p=2\) in the immediate-halt construction one has
\(r=2\) and \(s=3\). At alphabet size \(2^6\) the unrestricted
optimum at width one is four, while every encoder linear over
\(\FF_{64}\) requires at least five symbols and five suffice. At
widths one and two the unrestricted optimum can be realized by a
binary linear map under a choice of binary coordinates. From width
three on, extension-field linearity is also possible at the lower
cost. The separation is between linearity over the specified
extension and freedom to use the underlying prime field.

The duration of this discrepancy can be arbitrarily large on one
fixed graph. Use the immediate-halt program for every prime. For
each \(p\) take \(f=d_p\). Then \(\ceil{rs/f}=1\) and
\(s\ceil{r/f}=s\ge p+1\). At least the first \(p\) widths exhibit
a one-symbol difference, even though both limiting costs are four.

There is also a computability consequence for a graph whose prime
spectrum is undecidable. At an admitted prime \(p\) the maximum over
\(f\ge1\) of the number of widths with a strict difference is
exactly \(s-1\). Indeed
\[
 s\ceil{r/f}-\ceil{rs/f}
   =\left\lfloor s\big(\ceil{r/f}-r/f\big)\right\rfloor
   \le s-1,
\]
and equality holds for \(f=rs\). If a computable function of \(p\)
bounded this maximum on admitted primes, it would bound \(T(p)\)
there by \(s\ge T(p)+1\). Running the fixed machine to that time
would decide membership, a contradiction.

\subsection{What remains at three}

At a common site the four-output proof uses all three other
sites. Two supply the compared pair and the third supplies
the varying input. The abelian group law was deduced from the
resulting equality relations. The three-block linear construction
starts instead with addition already available in the ambient space.
A natural question is whether unrestricted prime spectra at rate
three can also realize every computably enumerable set. The linear
negative cases do not answer that question.

\subsection{Infinite families and approximation}

The dimension construction realizes arbitrary computably enumerable
supports with a special threshold function, and the matrix-unit
construction permits free choices at finitely many primes. A more
general problem asks which uniformly decidable relations \(R(p,t)\)
can be realized by finite attainment, subject to additive closure
in \(t\) and the constraints imposed by alphabet products. The
finite model criterion gives a sufficient condition in terms of
one finite ring presentation. It need not describe every coding
instance.

Finally, Theorem~\ref{asym} supplies a gap above three for each
negative instance. A uniform quantitative problem would ask for a
fixed positive separation across a whole hard family. The derivation
cost in Lemma~\ref{cost} grows with the computation, so its proof
provides no such separation. Nor does an undecidable equality test
by itself rule out an algorithm approximating the limiting rate to
prescribed additive precision.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{5pt}

\bibitem{AHLSW}
N.~Alon, A.~Hassidim, E.~Lubetzky, U.~Stav and A.~Weinstein.
Broadcasting with side information.
\arx{0806.3246}, 2008.

\bibitem{Anon}
Anonymous.
\emph{Undecidable asymptotic thresholds and the approximation problem
in index coding}.
Manuscript in \emph{Information Theory}, distributed by anadim,
2026, \S5, especially \S5.4.

\bibitem{BYBJK}
Z.~Bar-Yossef, Y.~Birk, T.~S.~Jayram and T.~Kol.
Index coding with side information.
\emph{IEEE Transactions on Information Theory} \textbf{57} (2011),
1479--1494. \doi{10.1109/TIT.2010.2103753}.

\bibitem{BBG}
T.~Bauer, G.~Blachar and B.~Greenfeld.
Rank-stability of polynomial equations.
\arx{2401.04676}, 2024.

\bibitem{BKL}
A.~Blasiak, R.~Kleinberg and E.~Lubetzky.
Index coding via linear programming.
\arx{1004.1379}, 2010.

\bibitem{BW}
M.~R.~Bridson and H.~Wilton.
The triviality problem for profinite completions.
\arx{1401.2273}, 2014.

\bibitem{CZ}
J.~Connelly and K.~Zeger.
Linear network coding over rings, Part II: Vector codes and
non-commutative alphabets.
\arx{1608.01737}, 2016.

\bibitem{CZrates}
J.~Connelly and K.~Zeger.
Capacity and achievable rate regions for linear network coding over
ring alphabets.
\arx{1706.01152}, 2017.

\bibitem{DR}
N.~Das and B.~K.~Rai.
Linear network coding: Effects of varying the message dimension on
the set of characteristics.
\arx{1901.04820}, 2019.

\bibitem{DFZ}
R.~Dougherty, C.~Freiling and K.~Zeger.
Linear network codes and systems of polynomial equations.
\emph{IEEE Transactions on Information Theory} \textbf{54} (2008),
2303--2316. \doi{10.1109/TIT.2008.920209}.

\bibitem{Dud}
A.~Dudenhefner.
Certified decision procedures for two-counter machines.
\emph{7th International Conference on Formal Structures for
Computation and Deduction}, 2022, article 16.
\doi{10.4230/LIPIcs.FSCD.2022.16}.

\bibitem{EEL}
M.~Effros, S.~El Rouayheb and M.~Langberg.
An equivalence between network coding and index coding.
\arx{1211.6660}, 2012.

\bibitem{ESG}
S.~Y.~El Rouayheb, A.~Sprintson and C.~N.~Georghiades.
On the index coding problem and its relation to network coding and
matroid theory.
\arx{0810.0068}, 2008.

\bibitem{KL}
P.~Krishnan and V.~Lalitha.
A class of index coding problems with rate \(1/3\).
\arx{1601.06689}, 2016.

\bibitem{KPY}
L.~K\"uhne, R.~Pendavingh and G.~Yashfe.
Von Staudt constructions for skew-linear and multilinear matroids.
\arx{2012.07361}, 2020.

\bibitem{KYearly}
L.~K\"uhne and G.~Yashfe.
Representability of matroids by \(c\)-arrangements is undecidable.
\arx{1912.06123}, 2019.

\bibitem{KY}
L.~K\"uhne and G.~Yashfe.
On entropic and almost multilinear representability of matroids.
\arx{2206.03465}, 2022.

\bibitem{Li}
C.~T.~Li.
Undecidability of network coding, conditional information inequalities,
and conditional independence implication.
\arx{2205.11461}, 2022.

\bibitem{LS}
E.~Lubetzky and U.~Stav.
Non-linear index coding outperforming the linear optimum.
\arx{0806.1919}, 2008.

\bibitem{MCJ}
H.~Maleki, V.~R.~Cadambe and S.~A.~Jafar.
Index coding: An interference alignment perspective.
\arx{1205.1483}, 2012.

\bibitem{MG}
H.~Meyn and W.~G\"otz.
Self-reciprocal polynomials over finite fields.
\emph{S\'eminaire Lotharingien de Combinatoire},
\href{https://www.mat.univie.ac.at/~slc/opapers/s21meyn.html}{B21d},
1989, 8 pp.

\bibitem{Ong}
L.~Ong.
Optimal finite-length and asymptotic index codes for five or fewer
receivers.
\arx{1606.05982}, 2016.

\bibitem{Yas}
G.~Yashfe.
On the recognition problem for limits of entropy functions.
\arx{2509.06302}, 2025.

\bibitem{Zel}
D.~Zelinsky.
Every linear transformation is a sum of nonsingular ones.
\emph{Proceedings of the American Mathematical Society}
\textbf{5} (1954), 627--630. \doi{10.2307/2032048}.
\end{thebibliography}
\end{document}